\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=29mm,top=27mm,bottom=30mm]{geometry}
\usepackage{booktabs,enumitem,tikz,float}
\usepackage[bookmarksnumbered,colorlinks,allcolors=blue!45!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Generalized star height at most two},
 pdfauthor={Xuyang Peng},
 pdfsubject={Finite prefix codes and periodic restarts},
 pdfkeywords={generalized star height, regular languages, nilpotent groups}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\F}{\mathbf F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\W}{\mathcal W}
\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\End}{\operatorname{End}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\res}[2]{[#1]_{#2}}
\newcommand{\dd}[2]{\|#1\|_{#2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}
\newcommand{\ex}{D_0}
\newcommand{\reg}{E_0}
\newcommand{\loc}{D_{\mathrm{loc}}}
\newcommand{\hF}{\widehat F}
\newcommand{\eff}{\mathrm{eff}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\calB}{\mathcal B}
\newcommand{\ttt}{\tau}
\newcommand{\bq}{\bar q}
\newcommand{\ad}{\mathbf a}
\newcommand{\de}{\mathbf d}
\newcommand{\unit}{\{\eps\}}
\newcommand{\oa}[1]{\href{https://github.com/openai/math/tree/main/preprints/#1-September-25-2026}{OpenAI Math preprint}}
\title{Generalized star height at most two\\[3pt]
\large Finite prefix codes and periodic restarts}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every regular language over a finite alphabet has generalized star height
at most two, with complement in the original free monoid. We give a
normal form in which each outer star iterates a finite union of
intersections of at most three languages of the form $AF^*B$, with $A,F,B$
finite. The construction bounds the lengths of all codewords in a
two-stage simulation of a finite monoid. Long periodic continuations
are read in fixed-length blocks under the same star that propagates
states through exceptional codewords. A finite record accounts for
insertions into a product even when the monoid is noncancellative.
For morphisms into finite monoids we obtain height one on fibers
restricted to words in which long powers from a fixed finite list
recur with bounded gaps. We also prove height one for modular counts
of arbitrary subsequences in finite prefix-code parsings and hence for
languages recognized by finite nilpotent groups. Lean~4 verifies the
upper bound of two, the normal form, the reduction of the height-one
conjecture and these height-one results.
\end{abstract}

\tableofcontents

\section{Introduction}

A generalized regular expression over a finite alphabet $\Sigma$ is built
from $\varnothing$, $\unit$ and singleton letters by union,
concatenation, complement in $\Sigma^*$ and Kleene star. Its height is
the maximum number of stars on a path in its syntax tree.
Write $h_\Sigma(L)$ for the minimum height of an expression for $L$.
Finite Boolean operations and concatenation preserve a common height
bound. We use words also for their singleton languages.

\begin{theorem}\label{thm:main}
Every regular language $L\subseteq\Sigma^*$ satisfies $h_\Sigma(L)\le 2$.
\end{theorem}

Here is a more precise statement. Call a language $AF^*B$, with
$A,F,B$ finite, a \emph{sandwich}. Let $\mathcal B_3$ consist of finite
unions of intersections of at most three sandwiches.

\begin{theorem}[Normal form]\label{thm:nf}
Every regular language belongs to the Boolean and concatenation closure
of the finite languages and the languages $K^*$ with $K\in\mathcal B_3$.
\end{theorem}

With intersection as an explicit operation, complement occurs only
outside stars. Corollary~\ref{cor:one} gives a smaller test class for
the conjecture that height one always suffices. Height zero already fails for
$(aa)^*$ over $\{a\}$, since finite and cofinite unary languages are
closed under the star-free operations.

Pin, Straubing and Th\'erien \cite[Theorems 7.3 and 8.1]{PST} proved
a height-one bound for languages recognized by groups of nilpotency
class at most two and gave a general reduction by inverse morphisms.
Three manuscripts of OpenAI give uniform upper bounds of thirteen
\cite{thirteen}, four \cite{four} and three \cite{three}. We use the
two successive splittings of \cite{three}. There the final search in
a codeword may follow a periodic word up to its first disagreement.
A single codeword test can therefore require one star before either
of the two splittings is performed.

\paragraph{Why a cutoff creates a problem.}
Stop a long periodic search and begin a new codeword. The resulting
finite prefix code now has two sorts of words which the outer splitting
must be able to skip. There are exceptional words, whose starting
positions are sparse among nearby alternatives, and restarts, which
can occur at every period. In a run of skipped words we can transmit a
state either at an early cut, using sparsity to read its offset, or far
inside a periodic piece, using the distance to a future disagreement.
We must use both kinds of cuts under one star. In particular, a factor
ending at an early cut can be followed by an arbitrary number of the
periodic blocks intended for the other kind of cut.

\paragraph{How the two cuts coexist.}
We make the restart length $N$ divisible by all the relevant periods.
A deep cut is measured from a nearby base chosen so that the first
restart returns to a prescribed phase. The decoder identifies the cut
from a sparse set of possible disagreement distances modulo $N$.
There are two further issues.
\begin{itemize}
\item An early suffix can recognize an exceptional start close to a
restart. We arrange that at most one such pair survives, give both
starts the same endpoint, and impose its single input-output constraint
by translation. For a disagreement that can move across a restart
we factor out a common final linear map.
\item Blocks inserted at an early cut may have different periods.
One coordinate of a tuple of products absorbs the entire insertion. The certificate at the cut
already quantifies over every value of this coordinate. A uniqueness
lemma makes the resulting translation independent of the parse.
\end{itemize}

Two independent height-one results close the paper.
Section~\ref{sec:powers} uses a cyclic sumset identity to handle
recurrent powers. Section~\ref{sec:nil} treats all finite nilpotent
groups by counting subsequences of arbitrary length, allowing
codewords as units and separate modular restrictions on the positions.

\paragraph{Formalization.}
The Lean~4 proofs of Theorems~\ref{thm:main}, \ref{thm:nf},
\ref{thm:powers} and~\ref{thm:sub} and Corollaries~\ref{cor:one}
and~\ref{cor:nil} use the expression semantics, finite monoid
representation and affine recovery lemmas from OpenAI's formalization
of~\cite{three}. The proofs and verification instructions are available at
\url{https://github.com/Galuisss/generalized-star-height-lean}.

\section{Two splittings and the normal form}\label{sec:target}

Fix a morphism $T:\Sigma^*\to M$ into a finite monoid, and put
$\ttt=|M|!$. We can assume $\Sigma\ne\varnothing$. Letters occupy
integer intervals $[i,i+1)$, and $T_{a,b}=T(w[a,b))$. Write $V=\F^M$
with basis $e_m$, acted on from the right by $e_m c=e_{mc}$.
On $U=V\oplus\F$ use the linear maps
\[
 (x,z)L(c)=(xc,z),\qquad (x,z)S_d=(x+zd,z).
\]
Write $L_{a,b}=L(T_{a,b})$. The lift of $F(x)=xc+d$ is
$\hF=L(c)S_d$. Lifts compose in reading order. We will repeatedly use
\begin{equation}\label{eq:power}
 c^{i+\ttt}=c^i\qquad(i\ge |M|),
\end{equation}
by repetition among the first $|M|+1$ powers starting at $1$.

\subsection{The required languages}

We construct a finite prefix code $E=\reg\sqcup\cl$. Every sufficiently
long word has a prefix in $E$. Its members are called episodes.
Each $e\in E$ has an affine map $F_e$ with linear part $T(e)$ on $V$.
Let $\ex\subseteq\reg$, $D=\cl\cup\ex$, and $W=D^*$.
For finite languages $P^o_x,Q^o_y$ the outer tests will satisfy
\begin{enumerate}[label=(\roman*)]
\item any prefix in $P^o_xQ^o_y$ of a word of $E^*$ is its first
episode $e$, in $\reg$, and $F_e(x)=y$,
\item every $e\in\reg\setminus\ex$ belongs to $P^o_xQ^o_{F_e(x)}$
for every $x$.
\end{enumerate}
Let $W_{xy}$ be the graph of the composite of the $F_e$ on $W$ from $x$ to $y$.
Then its analogue on $E^*$ is
\begin{equation}\label{eq:outer}
 E^*\cap\left[W_{xy}\ \cup\
 \left(\bigcup_i W_{xi}P^o_i\right)
 \left(\bigcup_{j,i}Q^o_jW_{ji}P^o_i\right)^*
 \left(\bigcup_j Q^o_jW_{jy}\right)\right].
\end{equation}
Indeed, starting at a true boundary, a word of $D^*$ consumes whole
episodes by prefix comparability. Each intervening pair consumes one
by (i). Conversely, split every episode outside $D$ by (ii).
This is the split identity of \cite[Section 2]{three}.

On $w=e_1\cdots e_m\in W$ we shall realize a map $G_w$ on $U$ by the
successive operations
\begin{equation}\label{eq:innerupdate}
 x\longmapsto x\hF_{e_i}+b_i(w).
\end{equation}
The translations may depend on the entire word. They must be the
same for all inputs and all parses. With $x,y\in U$ the graph will be
\begin{equation}\label{eq:inner}
 R_{xy}=W\cap\bigl(E_{xy}\ \cup\ P_x(J\cup Z_0)^*Q_y\bigr),
 \qquad E_{xy}=\begin{cases}\unit&x=y,\\\varnothing&x\ne y.\end{cases}
\end{equation}
Here $P_x,J,Q_y,Z_0$ are all finite. An ordinary factor in $J$
contains the receiving side of one cut followed by the sending side
of the next. The factors in $Z_0$ are blocks of length $N$ with no
state test.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.92cm,y=.74cm,font=\small]
\fill[blue!8] (0,0) rectangle (2.6,1);
\fill[black!8] (2.6,0) rectangle (6.8,1);
\fill[blue!8] (6.8,0) rectangle (12.9,1);
\fill[blue!8] (12.9,0) rectangle (15.6,1);
\draw (0,0) rectangle (15.6,1);
\foreach \x in {2.6,4,5.4,6.8,12.9} \draw (\x,0)--(\x,1);
\draw[dashed] (9.8,-.32)--(9.8,1.36);
\node at (1.3,.5) {send};
\foreach \x in {3.3,4.7,6.1} \node at (\x,.5) {$N$};
\node at (8.3,.5) {receive};
\node at (11.35,.5) {send};
\node at (14.25,.5) {receive};
\node at (9.8,1.75) {episode boundary};
\node at (1.3,-.48) {$P_x$};
\node at (4.7,-.48) {$Z_0^3$};
\node at (9.8,-.48) {$J$};
\node at (14.25,-.48) {$Q_y$};
\end{tikzpicture}
\caption{One possible factorization in \eqref{eq:inner}. Solid interior
lines are expression cuts. The dashed line joins the two tests inside one ordinary factor.}
\end{figure}

\begin{prop}\label{prop:reduce}
The constructions above imply Theorems~\ref{thm:main} and~\ref{thm:nf}.
\end{prop}
\begin{proof}
For $i,j\in V$ the graph on the skipped domain is
\[
 W_{ij}=\bigcup_{b\in U}
 R_{(i,1),(j,1)+b}\cap R_{0,b}.
\]
Indeed the difference of two outputs removes the composite translation
in \eqref{eq:innerupdate}. Distributing unions gives one common $D^*$
and two sandwiches, including the finite cases. In particular the middle
generator of \eqref{eq:outer} is in $\calB_3$. To see this, expand the
two finite contexts into single words $u,v$ and use
$u(K\cap K')v=uKv\cap uK'v$. The same class of expressions suffices for
all other factors of \eqref{eq:outer}, since finite sets are in $\calB_3$.

On $E^*$ subtract the output at $0$ from that at $e_{1_M}$ using finite
Boolean operations, obtaining $e_{T(w)}$. Every word is a product of
episodes followed by a word shorter than the maximum episode length,
by greedy parsing. Indeed a remainder with no episode prefix
must be shorter, as every sufficiently long extension has such a prefix.
Appending finite remainders of the required
values gives the fibers on $\Sigma^*$. Every regular language is a
union of fibers of its automaton's transition morphism.
\end{proof}

\subsection{One coordinate may be left unread}

\begin{lemma}[Shift table with prescribed entries]\label{lem:table}
For a nonempty finite set $A$ and finite binary vector space $S$,
every sufficiently large $g$ works as follows. Given
$f:A^g\to\End(S)$ one can choose $\beta:A^g\to S$ so that for each
$\ad\in A^g$ and $x\in S$ some coordinate $j$ satisfies
\begin{equation}\label{eq:line}
 xf(\ad[j\leftarrow m])+\beta(\ad[j\leftarrow m])=y
 \quad\text{for all }m\in A
\end{equation}
with the same $y$. The values of $\beta$ on any set of minimum
Hamming distance three may be prescribed.
\end{lemma}
\begin{proof}
Use the random table argument of \cite[Section 2]{three}, choosing
the free entries independently and uniformly. Conditional on the
central entry, at most one line through it contains any other
prescribed cell. On the remaining lines the events in
\eqref{eq:line} are independent, each of probability $|S|^{1-|A|}$.
A failure event thus has probability at most
$(1-|S|^{1-|A|})^{g-1}$ and uses only cells within distance one. There
are at most $|S|(1+g|A|+g^2|A|^2)$ events with centers within distance
two. Each event is independent of the joint family at greater distance. The finite local lemma in the form proved in \cite[Section 2]{three}
applies, since $4(1+|S|(1+g|A|+g^2|A|^2))(1-|S|^{1-|A|})^{g-1}\to0$.
\end{proof}

Fix $g\ge3$ for $A=M^4,S=V$ and $g'$ for $A=M,S=U$. All tables are
fixed before choosing any cuts. For $d_i,\tilde d_i\in M$ use the tuple
\[
 \de_i=(d_i,\tilde d_i,\tilde d_{i+1},\tilde d_{i+2})\quad (1\le i\le g)
\]
with cyclic indices and $f(\de)$ right multiplication by $d_1\cdots d_g$.
On the cells where every $d_i=\tilde d_i$, prescribe zero. A difference
in one prediction changes at least three coordinates, as required.
This lets a correctly predicted periodic input retain its linear action.

\subsection{Guide to the construction}

There are three separate choices at a boundary. The letters determine
the episode and the map $F_e$ before any split is tried. On the
skipped domain the letters of the entire word also determine the
translations $b_i(w)$. Only the last choice, a certificate for a
particular computation, depends on the current input state.
Table~\ref{tab:cuts} gives the cuts for coverage. Soundness must hold for all pairings.

\begin{table}[H]
\centering
\caption{Where the construction supplies a cut. The last four rows
partition the skipped episodes.}
\label{tab:cuts}
\small
\begin{tabular}{@{}l l l@{}}
\toprule
Episode & Cut for coverage & Source of the state test\\
\midrule
$\reg\setminus\ex$ & Outer & Lemma~\ref{lem:outer}\\
\midrule
$D$ with $H_s$ & Early, family 1 & \eqref{eq:factor} with common tail\\
$\ex$ without $H_s$, ordinary case & Early, family 2 & \eqref{eq:factor} with $R_e=\id$\\
Middle episode & Middle & Completed periodic head\\
$\cl$ without $H_s$, or marked exception & Deep & \eqref{eq:one}, \eqref{eq:two} or zero\\
\bottomrule
\end{tabular}
\end{table}

\noindent
The following notation stays in force through Section~\ref{sec:parameters}.
\begin{description}[style=multiline,leftmargin=26mm,font=\normalfont]
\item[$s,t,k,b_e$] The true episode start, reference origin $t=s+L$,
physical cut, and episode end. The outer sender uses an offset from
$t$, the early sender one from $s$.
\item[$I,\PP,\Delta$] The early part ends at $s+I$. Its offsets
form $\PP$, with differences $\Delta$. The end of this part is visible
to an early receiver even if it decodes a nearby start.
\item[$H_s,\eta,\zeta$] A head exception and two terminal marker returns.
All three use fixed windows independent of the large restart length.
The numerical displacement bound $H$ carries no subscript.
\item[$q,\bq,Q$] The first disagreement, its adjusted position, and
the outer clock anchor (a marker or $\bq$).
\item[$s^*,v,P_i$] The phase-normalized start, the base used for a
deep cut, and the offset of that cut from $v$. The base can come
from a neighboring start when an early receiver could recognize it.
\item[$N,\ell,\Pi$] The block length, a modulus for separating cuts,
and the width scale $\Pi=B_e\ell$ for the choice of an endpoint.
\end{description}

The clock and searches in Sections~\ref{sec:clock}--\ref{sec:ends}
control the number of exceptional origins. Sections~\ref{sec:early}--\ref{sec:record}
turn this bound into early tests and a word map.
Sections~\ref{sec:deep}--\ref{sec:verify} establish the deep tests
and the compatibility of all cuts. Section~\ref{sec:parameters}
gives the choices in dependency order.

\section{A clock with a uniform bound on exceptions}\label{sec:clock}

Write $\res{x}{m}$ for the least nonnegative residue and
$\dd{x}{m}=\dist(x,m\Z)$. Use the maximum of circular distances on a
finite product of circles $\T=\mathbb R/\Z$.

\begin{lemma}\label{lem:clock}
Let $\Lambda$ be a finite set of tags, $\mathcal A$ a finite set of
integers and $\mathcal O$ a finite set of nonzero integers. There are
subsets $I_a,J_a$ of a torus, a bad set $\W$, a radius $\rho_0>0$
and a velocity $\theta$ with the following properties.
\begin{enumerate}
\item At $z$ put an edge $a\to b$ if $z\in I_a+J_b$. The graph is
contained in the diagonal or consists of a single off-diagonal edge.
\item Off $\W$, every $I_a\cap(z-J_a)$ contains a ball of radius $\rho_0$.
\item For an absolute constant $C_*$,
\[
 \sup_z\#\{u\in\mathcal A:z+u\theta\in\W\}\le C_*,
 \qquad \mathcal O\theta\cap\W=\varnothing.
\]
These bounds hold in an open neighborhood of $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the coordinate tests of \cite[Section 3]{three}, with redundant
partitions and a tolerance for failed tests. Put $\epsilon=1/1024$.
Choose two lists of $l$ binary partitions of the tags. In the first
list for $a\ne b$ and $\{c,d\}\ne\{a,b\}$ at least $l/64$ partitions
put $a$ on the left, $b$ on the right and $c,d$ together. In the second
list each distinct pair is separated at least $l/64$ times. Independent
fair bits work for sufficiently large $l$, by the law of large numbers
and the finite number of requirements (each has probability at least
$1/16$).

For each first partition take one circle. On the left require
$\|i\|_1\le\eta$ for the sending coordinate and $\|j\|_1\ge4\eta$ for
the receiving coordinate, with $0<\eta<1/100$. Interchange the tests on
the right. A left-to-right edge has sum within $2\eta$ of zero, whereas
a same-side edge has sum at distance at least $3\eta$. If
$\|z\|_1>6\eta$ the diagonal splitting into $0,z$ in the appropriate
order has margin at least $\eta/2$.

Each second partition uses a batch of $2s+1$ circles. For type one
require in each coordinate that $i,j$ be within $1/16$ of
$\{0,1,3\}/6,\{2,4,5\}/6$, respectively. Their difference has distance
at least $1/24$ from zero. Their center sums cover the six multiples
of $1/6$, so every total can be split with margin $1/96$ by sharing
the error equally. For type two require each vector to have at least
$s+1$ coordinates within $1/100$ of zero. Their difference is within
$1/50$ of zero somewhere. If some total coordinate is within $1/200$
of zero, split it as $z_c,0$, and put zero in $s$ other positions on
each side, disjointly. This gives margin $1/400$. The two types thus
exclude reversed edges, since $i_a+j_b=i_b+j_a$ gives
$i_a-j_a=i_b-j_b$.

For membership in $I_a,J_a$ respectively allow at most $\epsilon l$
failed tests in each list, counting a batch as one test. Four witnesses
spoil fewer than $l/64$ tests per list, giving assertion 1. Put a
total in $\W$ if more than $\epsilon l$ first coordinates or more than
$\epsilon l$ batches fail the sufficient diagonal conditions above.
In failed tests split arbitrarily. The minimum of the three margins
works for assertion 2.

For first coordinates choose irrational speeds, then $\eta$ sufficiently
small that the images of distinct elements of $\mathcal A$ are more
than $12\eta$ apart and those of $\mathcal O$ miss the closed
$6\eta$-neighborhood of zero. Each coordinate then costs at most one
translate. In each batch supply one coordinate for every subset
$S\subseteq\mathcal A$ of size $F=(8\cdot10^6)^2$, with speed $v$
such that $Sv$ is a $1/400$-net. Include a speed so small that all of
$\mathcal O$ maps within $1/400$ of zero, and pad to odd size.

To obtain the net, take $K=10^6$ and choose $v$ uniformly.
Orthogonality gives
\[
 \mathbb E_v\left|\frac1{|S|}\sum_{a\in S}\exp(2\pi i jav)\right|^2
 =\frac1F \qquad(1\le j<K).
\] Thus for some $v$ twice the sum of the
absolute values is less than $1/4$. On every translate of $Sv$ the mean
of $K^{-1}|\sum_{j=0}^{K-1}\exp(2\pi i jx)|^2$ exceeds $3/4$ by
expansion, whereas at distance at least $1/400$ from zero the geometric
sum gives an upper bound $400^2/(4K)$. Hence fewer than $F$ translates
can fail a batch. Counting failures gives $C_*=(1+F)/\epsilon$.
All conditions on the finitely many speeds have slack.
\end{proof}

We shall use $\varphi(u)=u\theta$ with a final rational velocity of
period $n$. At any stage we may secure a finite $\rho_0/2$-net for
each of finitely many positive step sizes $b$, using consecutive
multiples of $b\theta$. Approximate the speeds with distinct sufficiently
large prime denominators exceeding the steps, and nonzero numerators.
The Chinese remainder theorem gives a whole product grid in as many
terms as the product of denominators. Secure radius $<\rho_0/4$ first.
Later approximations preserve the required finite nets by continuity.
Any translate of each progression then meets every ball in assertion 2.

\section{Local searches and outer cuts}\label{sec:local}

We describe the construction by interfaces. All choices of sizes made
in these descriptions are ordered in Section~\ref{sec:parameters}.
Tests on a factor only read letters of that factor. A required window
or search that does not fit causes rejection. A hypothetical origin
may be outside the factor since it serves only to specify coordinates.
Tests of the actual word end are confined to the last factor.

\subsection{Markers and roles}

For $d\ge2$ and $K>3d^2$ one can mark a two-sided word by a
translation-equivariant rule of some finite radius $r\ge K$. Marks
have spacing at least $d$, and absence of a mark in $[z-d,z+d]$
implies a period $<d$ on $[z,z+K)$. Indeed, in any fixed order of the
length-$K$ words with no such period, mark all occurrences of the next
word at distance at least $d$ from previous marks. Simultaneous choices
are separated by the period test, and each round increases the radius
by at most $d$ after reading the initial words. This is the finite
marker argument of \cite[Section 4]{three}. Two periodic continuations
of periods $a,b$ agreeing on $ab$ letters agree everywhere by their
common period $ab$. Consequently an interval free of marks gives a
single continuation on the union of its interior seeds. A two-sided
word of period $<d$ has no marks.

Let $s$ be a proposed start, $t=s+L$ for a large multiple $L$ of $n$.
The early positions will lie before $s+I$. All the following windows
are well after $s+I$. An outer cut is at $k=t+a$ with $a$ in a finite
list $\HH\subset B\Z$. A \emph{role} specifies a sublist. Fix a range
$H$ of small displacements with $B>2H$. The tag for a role has a fixed
finite collection of fields, independent of the lengths of the lists.
Write $w_0$ for a bound on the span of each main role.

Use $g+1$ searches $f_j^u$, $0\le j\le g$, in that order. At an
assigned center $t+z_j$ take the first mark of spacing $d$ in
\[
 [t+z_j+l_u,t+z_j+h_u],\qquad 0\le u<B,
\]
or $\bot$ if absent. For fixed $u$ a fault means that the result
changes under some displacement of $t$ of size at most $w_0$, or
that the search is empty but extending its right end by $E_d$ finds
a mark. A returned position is always compared in absolute coordinates.
Use nonnegative $l_u$ separated by more than $2(H+w_0)+2$,
$d>10(\max l_u+H+w_0+d_0+1)$ where $d_0$ is a preliminary spacing,
and $h_u>\max l_u+2d$ separated by more than
$2(H+\max(w_0,E_d))+2$.

The $j$th main role, $1\le j\le g$, lies between the windows for
$f_{j-1}$ and $f_j$ and contains a progression giving the clock net
of step $B$. Each $f_j^u$ also has a periodic role after its search
window. For a fault-free empty search the extension gives a periodic
interval in which this role can move by steps $p\ttt B$, where $p<d$
is the period. Start at a multiple of $B$ at least $r+(|M|+2)d$
past the right end and include all multiples of $B$ through a full
net of each such step. Take $E_d$ larger than this entire overhang
plus $2d$. At the first cut the search is readable on the left and
there have been at least $|M|$ periods. Hence the prefix product
stays fixed on the chosen progression by \eqref{eq:power}.

\paragraph{Two references.}
We need the index $u$ to be determined before the word enters a long
periodic continuation. Use the following references.
\begin{itemize}
\item Before all these searches take the first mark $a(t)$ within
$d_A\ge d$ of a center $t+z_A$, with spacing $d_A$. An empty search
gives a seed long enough for a periodic role of all steps $p\ttt B$,
$p<d_A$, after $|M|$ periods. This cut may lie inside the inspection
window of $a$.
\item After the ordinary searches use an additional search $f_*^u$
of the same form, with larger spacing $d_B$, at $t+z_B$.
Write $h_*=\max_u h_u$ for this search. With its marks take as $b(t)$
the first $m$ satisfying
\[
 -d_B-vS\le m-t-z_B\le h_*+d_B+vS,\qquad v=\res{m-t}{B}.
\]
An empty $b$ forces all $f_*^u$ empty. Give $f_*^u$ a periodic role
as above. Take $w_1$ larger than the spans of all preceding roles,
$S>2(H+w_1)+2$ and $d_B>10(BS+\max l_u+H+w_1+d_A+1)$.
\end{itemize}
References also return $\bot$ on failure to find a mark. Choose
$u=\res{a(t)-t}{B}$ if possible, otherwise $\res{b(t)-t}{B}$ if
possible. The local exception $\loc$ holds if $b$ changes under
a displacement in $B\Z$ of size at most $w_1$, if an ordinary search
has a fault at the chosen index, or if $a$ exists and $f_*^u$ has a
fault. When neither reference exists only the first condition applies.

\begin{lemma}\label{lem:local}
In a set of origins of diameter at most $2H$ distinct modulo $B$,
at most $K_*=2+6(3(g+1)+3)$ have $\loc$.
\end{lemma}
\begin{proof}
Each moving end of the search for $b$ sweeps less than $d_B$, including
the extra displacements, so meets at most one mark. For a fixed mark
the $v$'s are distinct and are unchanged by the extra displacements.
The separation $S$ gives at most one instability at each end.
There are at most three possible values of $b$ other than $\bot$,
from the two end regions and the first mark of the common interior.
The region for $a$ has length less than $3d_A$, giving at most three
values too. For a fixed reference value the indices $u$ are distinct.
The left ends of an ordinary search sweep less than $d$ and at most
one index can move past a mark. The first mark after a left end
has at most two possibilities, the mark in this sweep and the next
one. Each can give a right-end or extension fault for at most one
index by the spacing of the $h_u$. The extra search obeys the same
count with $d_B$. Summing gives the bound.
\end{proof}

\subsection{The outer map and its two independent tests}\label{sec:outermap}

For $e\in\reg$ let $b_e$ be its end, $Q$ a clock anchor, and
$d_e=b_e-(N-30\Pi)$, where $N,\Pi$ are specified below. The point
$d_e$ is beyond all the local searches. At a cut $k$ the receiving
test will require that for every hypothetical start
\begin{equation}\label{eq:hyp}
 s'=k-L-a',\qquad a'\in\HH,
\end{equation}
the terminal rule gives class $\reg$, the same anchor and the same
end, exactly the end of the receiving factor. All these data are
read on the right. Call this the common guard.

For now let $A_0,C_0\in M$ and the predictions $\tilde d_i$ be
computed from a fixed window starting at $s+I$, before every cut.
They will satisfy
\begin{equation}\label{eq:pred}
 A_0C_0 T_{s+I,d_e}=T_{s+I,d_e}.
\end{equation}
For initial state $x\in V$, every sending tag $\xi$ requires its
field $X(\xi)$ to equal $xT_{s,s+I}A_0$, and
$\varphi(k-t)\in I_\xi$. Every receiving tag $\lambda$ requires the
common guard, $\varphi(Q-k)\in J_\lambda$, and outputs
$Y(\lambda)T_{d_e,b_e}$. These requirements apply even when the
tags describe different roles.

If the clock at $\varphi(Q-t)$ has a single unequal edge
$\xi\to\lambda$, define
\begin{equation}\label{eq:unequal}
 F_e(x)=xT_{s,b_e}+
 \bigl(Y(\lambda)-X(\xi) C_0T_{s+I,d_e}\bigr)T_{d_e,b_e}.
\end{equation}
Any successful pair uses just that edge, and \eqref{eq:pred} gives
the stated output. In the diagonal case take $F_e(x)=xT_{s,b_e}$
if $b(t)$ is absent, if $a(t)$ exists and $f_*^u$ is empty, or if
an ordinary search at the chosen index is empty. In all other cases
write
\[
 \lambda_j=f_j^u(t),\quad A=C_0 T_{s+I,\lambda_0},\quad
 d_i=T_{\lambda_{i-1},\lambda_i},\quad C=T_{\lambda_g,d_e}.
\]
Use the predicted table of Lemma~\ref{lem:table} and set
\begin{equation}\label{eq:mainmap}
 F_e(x)=xT_{s,b_e}+\beta(\de)T_{\lambda_g,b_e}.
\end{equation}

Here are the remaining checks. A check on the right for all starts
of one role uses just its sublist in \eqref{eq:hyp}. Each check of a
search $f$ uses the $u$ of the tag.
\begin{itemize}
\item In every periodic role the sender verifies a field
$m=C_0T_{s+I,k}$ and the receiver checks $Y=XmT_{k,d_e}$.
In the left reference role the receiver also requires $b(t)$ absent
at every start of the role. Neither side tests $a(t)$ in this role.
In the additional search role the sender requires $a(t)$ present,
checks $u$ from it and verifies $f_*^u$ empty.
\item For an ordinary periodic or main role the sender checks the
claimed presence or absence of $a(t)$ and, if present, the index
from $a(t)$. If absent, the receiver requires $b(t)$ present at the
same position for every start of that role, with
$\res{b(t)-k}{B}=u$. In an ordinary periodic role the sender also
checks that the indicated ordinary search is empty.
\item A main tag specifies $j,X,Y,Y',A,C,\de_{-j}$ as well as the
reference choice and $u$. The sender checks $\lambda_0,\ldots,
\lambda_{j-1}$ exist, verifies $A$, the actual entries for $i<j$
and all listed predictions, and checks
\[
 XA f(\de[j\leftarrow z])+\beta(\de[j\leftarrow z])=Y'
 \quad(z\in M^4),\qquad Y=Y'C.
\]
The receiver requires $\lambda_j,\ldots,\lambda_g$ present at identical
positions for all starts of the role, and checks the actual entries
for $i>j$ and $C$. When the tag reports $a(t)$ present, the receiver
also checks $f_*^u$ present for every such start.
\end{itemize}

\begin{lemma}\label{lem:outer}
Every successful outer pair starting at an episode boundary consumes
one episode in $\reg$ and transmits $F_e$. Every input has such a pair
when $\loc$ fails, the clock is off $\W$, and the common guard holds
at every scheduled cut.
\end{lemma}
\begin{proof}
The true start occurs in \eqref{eq:hyp}. In the diagonal case the
tags coincide and the true start is among the hypotheses of that role.
All checked indices are correct since $B\mid k-t$. The periodic checks
imply one of the linear cases, and the main certificate specializes
to the actual missing coordinate. This proves soundness together with
\eqref{eq:unequal}.

For existence, if both references are empty use the left reference
role. If $a$ exists and the additional search is empty use that search.
Otherwise use an empty ordinary search if available. In each case the
prefix field $m$ is fixed along the indicated periodic progression,
and $Y$ is fixed by multiplication. In the remaining case choose
$j$ by Lemma~\ref{lem:table} for $XA$. The absence of faults ensures
all required same-role agreements, using $w_0$ for main roles and
$w_1$ for $b$. In every case a fixed tag works throughout a progression
apart from the clock tests. The net meets the diagonal ball.
\end{proof}

In particular the correction $F_e(0)$ is independent of $T_{s,s+I}$
and can be applied by a translation at $d_e$ followed by ordinary
multiplication. This localization will also apply to the homogeneous
lift.

\section{The finite code}\label{sec:ends}

\subsection{Phases and terminal searches}
The early cut offsets form a finite set $\PP\subset(0,I/2)$.
Write $\Delta=\PP-\PP$ and $j\Delta$ for its $j$-fold sumset.
Take $H$ larger than $10I$, and an endpoint modulus $B_e\mid B$
separating the elements of $2\Delta$. Write $w$ for a bound on the
diameter of $\HH$. A terminal marker rule has spacing $d_\bullet$
much larger than $H,w,d_B$ and seed length $K_\bullet>3d_\bullet^2$.
At $z=t+o_\bullet$, well after all outer cut windows, take the first
marker $m$ satisfying
\begin{equation}\label{eq:terminal}
 |m-z|\le a d_\bullet+\res{m-z}{B_e}S_\bullet,\qquad a=1,3,
\end{equation}
returning $\eta,\zeta$ respectively, or $\bot$ on absence. Here
$S_\bullet>4(H+w+1)$ and $d_\bullet>10(B_eS_\bullet+H+w+d_B+1)$.
Let $Z$ mean that either return changes on moving $t$ by a multiple of
$B_e$ of size at most $w$. If one nearby origin has $\eta$, the others
have $\zeta$. The seeds at nearby origins without $\eta$ give the same
periodic continuation and first disagreement $q$ with the letters to
the right, if reached. Throughout, nearby origins in these comparisons
are within $2H+w$.

A template is a two-sided periodic word of least period $p<d_\bullet$,
up to translation. Its phases are elements of $\Z/p\Z$ relative to a
fixed representative. Put $R_*=d_\bullet^2+|M|d_\bullet$.
A window of this length admitting such a continuation determines it
uniquely. A template is small for $p<d_0$, large otherwise.
For a small template every phase is standard. For a large one fix a
standard phase $\gamma_\theta$ in each residue class $\theta$ modulo
$\gcd(p,B_e)$. The following properties will be arranged.
\begin{enumerate}[label=(\alph*)]
\item On a pure continuation, $\loc$ is false at all phases in
$\gamma_\theta+2\Delta$ and in
$\gamma_\theta+r_0-\PP+\Delta$, where $r_0$ is fixed per template.
No phase in $\gamma_\theta+r_0-\PP$ is standard for a large template.
For small templates $\loc$ is always false on a pure continuation.
\item Legal phases for starting a block in $Z_0$ are the standard
phases plus $r_0$. For large templates the first $M_0$ letters from
any legal phase trigger a one-sided test described in
Section~\ref{sec:params-early}.
\end{enumerate}
Call a phase \emph{near} if it is standard plus an element of $\Delta$.
On extrapolating the template to an origin $s$, replace $s$ by
$s^*=s+\alpha_s$. At a standard phase put $\alpha_s=0$. Otherwise
take the unique multiple of $nB_e$ in
\[
 (-U_0-\operatorname{lcm}(nB_e,p),-U_0]
\]
bringing the phase to its standard representative. This exists since
$\gcd(n,p)=1$. Thus $-U_*\le\alpha_s\le0$ for
$U_*=U_0+nB_e d_\bullet$. Take $U_0$ larger than the entire fixed
head of searches, including their displaced windows, plus
$M_0+R_*+w+I$. This negative displacement will put the head of a
subsequent episode strictly before certain cuts.

For $e\in\reg$ the anchor $Q$ is $\zeta$ if present. Otherwise set
\[
 Q=\bq=q+\delta(c,c'),
\]
where $c$ is the seed template and $c'$ the template of
$[q,q+R_*)$. If the latter does not exist take $\delta=0$.
The bounded adjustments $0\le\delta\le K$ are fixed in
Section~\ref{sec:params-clock}. All physical lengths use $q$ itself.

We can now specify the predictions in \eqref{eq:pred}. From the window
of length $R_*$ at $s+I$ extrapolate a template, when possible, and
compute its $\alpha_s=-a$. Let $C_0$ be the product of the $a$ predicted
letters before $s+I$, and $A_0$ the product of the first $a'$ predicted
letters starting there, where $a'\ge0$ is least with $p\ttt\mid a+a'$.
Then $A_0C_0$ consists of whole turns and \eqref{eq:pred} follows from
\eqref{eq:power} on the actual window. Run the local searches on the
extrapolation for the predicted interval products, using a default
tuple if they are unavailable. With no template take $A_0=C_0=1$
and the default tuple.

\subsection{Endpoints}\label{sec:endpoints}
Choose $\ell\equiv1\bmod B_e$ much larger than the head and $U_*$,
put $\Pi=B_e\ell$, and take $N$ a sufficiently large multiple of
$n,\Pi,B$ and all $p\ttt$. Set
\[
 L_u=N-25\Pi+u\ell,\qquad T_u=N-20\Pi+u\ell,\qquad R=N-12\Pi.
\]
The subscript $u$ here denotes an endpoint residue, independent of
the local search index.

\paragraph{No $\eta$.}
Use the seed, $r=q-s^*$, $u=\res r{B_e}$. Search only before
$s^*+R$. Choose $\reg$ for $r<T_u$, otherwise $\cl$, including
absence of a disagreement in the search. For $\reg$ set
\begin{equation}\label{eq:ends}
 b_e=\begin{cases}
 s^*+N-2\Pi+\res{r-u\ell}{\Pi},&r<L_u,\\
 q+15\Pi,&L_u\le r<T_u .
 \end{cases}
\end{equation}
Writing $a=\res{r-u\ell}{\Pi}$, declare an endpoint fault if
\begin{align*}
 &|r-L_u|\le w+U_*\quad\text{or}\quad T_u-w-U_*\le r<T_u,\\
 &\text{or}\quad r<L_u,\quad
 \begin{cases}
 a\in[0,w]\cup[\Pi-w-U_*,\Pi),&\alpha_s=0,\\
 \dd a\Pi\le w+U_*,&\alpha_s<0 .
 \end{cases}
\end{align*}
The narrower first interval at standard phases will matter.

\paragraph{With $\eta=m$.}
Choose $\reg$. Take a second seed of length $R_*$ at $m+K_{\rm aux}$,
after all nearby original seeds and still in the fixed head. With
$u_m=\res{m-s}{B_e}$ put
\[
 v_0=s-3\Pi+\res{m-s-u_m\ell}{\Pi}.
\]
Normalize $v_0$ by the second seed as above if it admits a template,
obtaining $v_s$, otherwise take $v_s=v_0$. Thus
$-3\Pi-U_*\le v_s-s<-2\Pi$ and $B_e\mid v_s-s$.
If the second seed has a first disagreement $q$ with
$N-21\Pi\le q-v_s<R$, take $b_e=q+15\Pi$, otherwise $b_e=v_s+N$.
Search only before $v_s+R$. A rounding fault means
$\dd{m-s-u_m\ell}{\Pi}\le w$.

\paragraph{Two sources of exceptions.}
The head condition $H_s$, in both classes, is the disjunction of
$Z,\loc$, a rounding fault with $\eta$ present, and
\[
 \zeta\ne\bot,\qquad \varphi(\zeta-t)\in\W .
\]
The set $\ex$ consists of the episodes in $\reg$ with $H_s$,
$\varphi(Q-t)\in\W$, or an endpoint fault. Thus Lemma~\ref{lem:outer}
will supply a cut on $\reg\setminus\ex$ once the common guard is verified. For an origin with
$\eta$ absent put $v_s=s^*$ provisionally. In Section~\ref{sec:early}
we define a possible \emph{contact} with a start $h$ satisfying $H_h$.
The contact uses only head information and has $h-s\in\Delta$.

\paragraph{Restarts.}
For a $\cl$ episode use $v=s^*$ except that when $H_s$ is false and
there is a contact, use $v=v_h$. Use the original continuation at $s$,
searching to $v+R$ exclusively, and put
\begin{equation}\label{eq:restart}
 b_e=\begin{cases}q+15\Pi,&q<v+R,\\
 v+N,&\text{otherwise}.\end{cases}
\end{equation}
On a contact, the seed at $h$ (second seed when $\eta$ is present
there) gives this same continuation. Indeed the periodic part of
the $\cl$ episode covers the second seed, and original seeds overlap.
All statements about $q$ beyond a search cutoff can equivalently be
read as statements about the word extended to the right. No such
extension is needed to decide the rule.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.8cm,y=.7cm,font=\small]
\fill[black!6] (0,0) rectangle (5,.8);
\fill[blue!12] (5,0) rectangle (13,.8);
\fill[black!6] (13,0) rectangle (17,.8);
\draw (0,0) rectangle (17,.8);
\foreach \x in {5,9,13} \draw (\x,-.22)--(\x,1);

\node at (2.5,.4) {rounded end};
\node at (9,.4) [fill=blue!12,inner sep=1pt] {$q+15\Pi$};
\node at (15,.4) {$v+N$};
\node at (5,-.6) {$L_u$};
\node at (9,-.6) {$T_u$};
\node at (13,-.6) {$R$};
\draw[<->] (0,1.32)--(9,1.32) node[midway,above] {$\reg$};
\draw[<->] (9,1.32)--(17,1.32) node[midway,above] {$\cl$};
\end{tikzpicture}
\caption{Endpoint as a function of $q-s^*$ without $\eta$ and with
$v=s^*$. The class changes inside a region with one absolute endpoint
rule. The horizontal scale is schematic.}
\end{figure}

\begin{lemma}\label{lem:guard}
These rules give a finite prefix code, with lengths in
$[N-11\Pi,N+4\Pi]$. On $\reg\setminus\ex$ every outer cut has the
common guard.
\end{lemma}
\begin{proof}
A contact displaces the base from $s^*$ by at most $H+2U_*$
without a marker at $h$, and by between $-3\Pi-\ell/10$ and
$-2\Pi+\ell/10$ with one. Thus a restart using $q+15\Pi$ has
$q-s\ge N-20\Pi-U_*$. The length bounds now follow from the endpoint
formulas. All decisions finish before $s+N-11\Pi$, since the latest
search is bounded by $s+R+H+U_*$ with room for the adjustment window.
The selected length is then consumed irrespective of the remaining
letters. Every word of length at least $N+4\Pi$ has an episode prefix.

At an outer cut the origins differ by multiples of $B_e$ of size
at most $w$. Absence of $Z$ gives common returns, hence a common anchor
by overlap if needed. With $\eta$ present, $u_m$ is fixed, and absence
of the rounding fault fixes the absolute $v_0$ and hence $v_s$.
Otherwise $u$ is fixed and $r$ changes by at most $w+U_*$, or within
$[-w,w+U_*]$ at a standard phase. The excluded faults ensure the same
branch of \eqref{eq:ends} and the same quotient on division of
$r-u\ell$ by $\Pi$ in the first branch. This fixes the absolute end.
These checks need only terminal windows after the cut, including the
extrapolation used for normalization.
\end{proof}

\begin{lemma}[Sparsity]\label{lem:sparse}
Among the origins $s+2\Delta$ at most
$K_e=200(1+K_*+C_*)$ have a head exception or belong to $\ex$.
\end{lemma}
\begin{proof}
All these windows are evaluated on the same letters. Lemma~\ref{lem:local}
handles $\loc$. Each end of each search in \eqref{eq:terminal} sweeps
less than one marker spacing. For that marker the residues are distinct
and unchanged by the extra displacements in $B_e\Z$. Thus $Z$ costs
at most four origins. Each search sees at most ten possible markers.
For each fixed $\zeta$, Lemma~\ref{lem:clock} with $[-H,H]\subseteq
\mathcal A$ costs at most $C_*$, and the origins without $\zeta$ that
need the test share $q$ and the adjustment window. For each fixed
$\eta=m$ at most one origin has a rounding fault, by separation of the
$u_m\ell$ modulo $\Pi$. Likewise for the common $q$ all endpoint
faults force $\dd{r-u\ell}\Pi\le w+U_*$. The residues $u$ are distinct
since $B_e\mid\alpha_s$ at every origin. The circular separation is at
least $\ell-2H-2U_*$. This proves the stated bound.
\end{proof}

\section{Early positions and competing starts}\label{sec:early}

We specify the head contacts deferred above. Use two families of early
positions, each with its own eligibility predicate. Family 1 uses $H_s$.
Family 2 starts with origins in $\ex$ for which $H_s$ is false and
deletes the marked exceptions defined below. Both predicates refer
to the rule at the proposed origin, independently of
whether it is an actual boundary. Assume that a sum of four members of
$\PP$, with repetitions allowed, determines the multiset of summands.
In particular nonzero ordered differences are unique.

\subsection{Selection from one side}

At $k$, for either family separately, look for exactly one eligible
origin in $k-\PP$, using \emph{all} positions. If found, require its
offset to belong to this family. Each offset carries a reference search
and a total order on residues modulo $2H+1$. The reference must be
stable, meaning that it returns the same absolute anchor at every
displacement up to $\max\PP$ in either direction. Use as score the
rank of the anchor minus the origin modulo $2H+1$ in the indicated
order. Call the position selected if it passes these tests and its
score is strictly smaller than those of all passing positions in
$k+\Delta$ with different decoded origins. Competitors are tested
before score comparison. All windows are required in full.

Each family 1 fault witnesses a mark in one of a bounded number of
intervals. The interval covering the displaced terminal searches
works for $Z$, a bad clock at $\zeta$ or a rounding fault at $\eta$.
For $\loc$ take one interval per reference or search, covering all
its indices, sweeps and extensions. This gives a number of intervals
bounded in terms of $g$. For each interval
use three first-mark searches expanding both ends by
$2H+j(4H+1)$, $j=0,1,2$. At most one choice per end can be unstable,
since the three end bands are disjoint and their union spans less
than one marker spacing. Require a mark. For family 2 use the same
three expansions of radius $5d_\bullet$ about $z$. If a stable search
is empty, use the seed disagreement $q$ as anchor, requiring $\zeta$
absent. On a true family 2 origin without a reference mark the
disagreement exists, and the displaced seeds give the same $q$.
One may search up to the common available bound $s+R+2H$ for this
comparison. In particular the family 1 selection is entirely in the
fixed head.

For $H_s$ false there is at most one family 1 selection in $s+\PP$.
Indeed two selections there would see each other, hence decode the
same origin. Uniqueness of ordered differences would make it $s$.
If there is one, write
\begin{equation}\label{eq:contact}
 k_0=s+p=h+p',\qquad h\ne s.
\end{equation}
This is the contact used in \eqref{eq:restart}. Call it marked if
$\eta$ exists at $h$, unmarked otherwise.

\paragraph{The deletion and the middle case.}
Call an episode in $\ex$ a \emph{marked exception} if $H_s$ is false,
it has a marked contact, $\eta$ is absent at $s$, and
$T_u-w-U_*\le r<T_u$. Then $\zeta$ is present at $s$.
For a different purpose single out the \emph{middle episodes} in $\ex$
without $\eta$ for which $[s+I,q)$ is pure on the seed continuation,
the phase at $s$ is near and $q-s^*\ge0.65N$. Their local and terminal
windows are pure. Property (a) of the phases excludes a head exception
at every start in $s+\Delta$, so there is no contact. Keep these episodes
eligible for family 2 in all comparisons, but forbid the early
receiving test from finishing on a decoded middle episode.

\paragraph{Final exclusions.}
Reject either selection if $k-\PP$ contains an eligible origin of the
other family. For a family 2 selection decoding $h'$, also require
every family 1 selection in $k+\Delta$ to lie in $h'+\PP$.
These checks use selections before final exclusions.

\begin{lemma}\label{lem:select}
If the true origin is eligible, a surviving selection at $s+p$ decodes
$s$. For an ineligible origin with a contact, only the pair
\eqref{eq:contact} can survive. For an ineligible origin without a
contact at most one family 2 pair can survive. For each eligible origin
and each required kind of position, with a suitable reference and
order, at most $6K_e$ copies are lost in selection and final exclusions.
\end{lemma}
\begin{proof}
Eligibility forces the first assertion by uniqueness and the
other-family exclusion. In the contact case a family 2 selection
cannot occur at $k_0$ because of $h$. At a different $k$ the final
test would put $k_0,k$ in both $s+\PP$ and $h'+\PP$, forcing $s=h'$.
The remaining uniqueness follows as in the proof for family 1.

For coverage fix a stable reference and an order giving $s$ priority
among eligible same-offset neighbors. Stability gives them the same
anchor and their residues differ. By Lemma~\ref{lem:sparse} there
are at most $K_e$ residues to compare. A list of
$O(K_e^2\log(2H+2))$ orders suffices for all sets and distinguished
elements, since a random order succeeds with probability at least
$1/K_e$ and there are at most $(2H+2)^{K_e+1}$ requests.

At $k=s+p$ an extra eligible origin costs at most $K_e$ choices of $p$
by uniqueness of differences, counting both families. A competitor
at $s+p+i-j$ decoding offset $p'$ has displacement $p+i-j-p'$.
If $p'=p$ use the order, and if $j=p$ the true origin participates
at $s+i$, so uniqueness suffices. In all other cases the positive
summand $p$ survives cancellation. For each nonzero displacement
the reduced positive and negative multisets are unique, by moving
terms across an equality and using the four-sum condition. Thus at
most two $p$'s are lost per displacement. For the last exclusion
of family 2, $p'\ne p$ because the families are disjoint and $j=p$
is exempt. The same count applies. The total is at most $6K_e$.
\end{proof}

The comparisons use sparsity only on $2\Delta$. Looking up a contact
inside eligibility of family 2 can require head data on $4\Delta$.
The searches and the window at $s+I$ for a decoded origin start after
the cut, since $I>2\max\PP$ and all searches are later still.

\section{State updates at an early cut}\label{sec:states}

\subsection{A common final map}

Use the following conventions on the skipped domain $W$.
At a family 1 origin use $v=v_s$. At a restart without $H_s$ use the
base in \eqref{eq:restart}. For a marked exception use $v=v_h$.
In these cases put $u_0=v+40\Pi$.
This point follows $d_e$ whenever $e\in\reg$ and precedes every deep
cut. For $e\in\reg$ write the actual lift as
\begin{equation}\label{eq:sigma}
 \hF_e=L_{s,u_0} S_{\sigma_e} L_{u_0,b_e},
\end{equation}
transporting the correction from $d_e$ to $u_0$. At a family 1
restart take $F_e$ linear and $\sigma_e=0$.

When $b_e=q+15\Pi$ is selected and $N-22\Pi\le q-v<R$, complete
$[v,q)$ by the template, using the real letters after $q$.
For an origin with $\eta$ use its second seed here. The phase at $v$
is standard. The completed episode has end $b_e$ by
\eqref{eq:ends} or \eqref{eq:restart}, since $q-v$ exceeds every $L_u$
and no nearby head exception occurs. If it belongs to $\reg$, let
$\rho$ be its correction at $u_0$ as in \eqref{eq:sigma}. In every
other case put $\rho=0$. Define
\begin{equation}\label{eq:tail}
 R_{v,q}=S_\rho L_{u_0,b_e}.
\end{equation}
This rule is used only when the specified continuation is available,
with zero correction otherwise.

\begin{lemma}\label{lem:tails}
For a restart without $H_s$ having a contact, and for a marked
exception, the true end and that of the family 1 origin $h$ agree.
They give the same map \eqref{eq:tail}.
\end{lemma}
\begin{proof}
For an unmarked contact, $v=h^*$ differs from $s^*$ by at most
$H+2U_*$. A disagreement for a restart therefore has $q-v>N-22\Pi$,
above every $L_u$. The two rules use $q+15\Pi$ before $v+R$ and
$v+N$ otherwise. With a marked contact the second seed at $h$ lies in
the continuation from $s$. For either a restart or a marked exception
\[
 q-v\ge N-18\Pi-\ell/10
\]
whenever the disagreement is reached, because $v-h<-2\Pi$.
The second-seed branch agrees with \eqref{eq:restart}. For a marked
exception $q-v<R$ and \eqref{eq:ends} also gives $q+15\Pi$.
In the marked cases $\rho=0$, since $q-v$ exceeds every $T_u$.
\end{proof}

For a restart without $H_s$ having a contact define its lift by
\begin{equation}\label{eq:B}
 B_s=L_{s,u_0}S_{\sigma_s},\qquad \hF_e=B_s R_{v,q}.
\end{equation}
Set $\sigma_s=0$ at an unmarked contact. At a marked one $\zeta$ is
present at $s$ and its clock is good. Use the diagonal rule of
Section~\ref{sec:outermap} at $u_0$, namely zero in the linear cases
and $\beta(\de)T_{\lambda_g,u_0}$ otherwise. This is known before
the deep cut. At a marked exception the same formula gives exactly
the previously assigned lift by Lemma~\ref{lem:tails}. At all remaining
restarts take $\hF_e=L_{s,b_e}$. In particular every lift has the
required physical linear part on $V$.

\subsection{Early certificates}

Partition $[0,I)$ into $g'$ intervals with boundaries
$0=\beta_0<\cdots<\beta_{g'}=I$, and denote their actual products
starting at $s$ by $\ad$. In each interval provide positions of both
families. For a family 1 origin use
\[
 \psi_e(m)=L(mT_{s+I,u_0})S_{\sigma_e-\rho},\qquad R_e=R_{v,q}.
\]
For a family 2 origin other than a middle episode let $\psi_e(m)$
be $\hF_e$ with $T_{s,s+I}$ replaced by $m$, and put $R_e=\id$.
In both cases
\begin{equation}\label{eq:factor}
 \psi_e(a_1\cdots a_{g'})R_e=\hF_e.
\end{equation}
The entire map $\psi_e:M\to\End(U)$ and $R_e$ are computed from
$s+I$ onwards, by the localization of the outer correction and the
definitions of the bases for eligible origins.

For each $\psi$ choose a table $\beta_\psi$ by Lemma~\ref{lem:table}
for $f_\psi(\ad)=\psi(a_1\cdots a_{g'})$. A position $p$ carries its
family, interval $j$, $X_p,Y_p\in U$, $\ad_{-j}$, $\psi$, a reference
and an order. The sender ends at $s+p$, requires input $X_p$, checks
the products before interval $j$ and verifies
\[
 X_p f_\psi(\ad[j\leftarrow m])+
 \beta_\psi(\ad[j\leftarrow m])=Y_p\qquad(m\in M).
\]
It does not test eligibility. The receiver decodes a position $p'$
by Section~\ref{sec:early}, excludes middle episodes, checks $\psi$,
the products after its indicated interval, and the exact end for its
decoded origin. It outputs $Y_{p'}R_e$ for that origin. Additional
tests separating early and deep cuts are given in
Section~\ref{sec:cross}.

\subsection{Translations imposed by the tests}\label{sec:trans}
For the moment write $\ad^\eff$ for the actual tuple. In
Section~\ref{sec:record} it will include any earlier blocks to be
accounted for. A superscript $\eff$ on a map means that the product
of this tuple replaces $T_{s,s+I}$ in its physical product.
All other fields, including translations of outer maps, are unchanged.

Use the following translations in \eqref{eq:innerupdate}.
\begin{enumerate}
\item At an eligible episode with an early receiver take
$\beta_{\psi_e}(\ad^\eff)R_e$. At a middle episode take zero.
\item At a restart without $H_s$ with contact \eqref{eq:contact}, or a
marked exception, use
\begin{equation}\label{eq:one}
 b^{(1)}=(Y_{p'}-X_p B_s^\eff)R_{v,q}.
\end{equation}
Use this rule even if the contact subsequently fails an exclusion.
\item At a restart without $H_s$ or contact, if a family 2 pair
$s+p=h+p'$ survives the selection and exclusions and decodes a
nonmiddle episode, use
\begin{equation}\label{eq:two}
 b^{(2)}=Y_{p'}-X_p L_{s,b_e}^\eff.
\end{equation}
Otherwise use zero. Decide this before checking products and
certificates.
\end{enumerate}

For \eqref{eq:two} both origins lack $\eta$ and use the same
disagreement, since a family 2 origin $h$ is in $\reg$ with $H_h$ false.
Indeed if $\eta$ were present at $h$, every reason for membership in
$\ex$ would already be a head exception.
The classifications differ, so
\[
 N-20\Pi-H-2U_*\le q-s^*< N-19\Pi+H+2U_* .
\]
Both ends are $q+15\Pi$, by the common interval between all the $L_u$
and $R$. This locates the only late dependence of \eqref{eq:two}.
Without insertions, Lemma~\ref{lem:select} and \eqref{eq:factor}
now prove correctness of every early pair. Indeed for a true selection
substitute the missing product into the certificate. In the two other
cases substitute the sending input $X_p$ into \eqref{eq:one} or
\eqref{eq:two}, using Lemma~\ref{lem:tails} in the former.

\section{What must be remembered across a restart}\label{sec:record}

The set $Z_0$ in \eqref{eq:inner} consists of the length-$N$ words
starting at legal phases of the templates. We now finish defining the
map $G_w$ on the actual episode parsing of $w\in W$. This definition
precedes any choice of expression cuts.

\subsection{Extending a coordinate}

Call an episode a bridge if it is a length-$N$ restart with a suffix
from some early position to its end entirely on a small template.
For consecutive episodes $e,e'$ starting at $s,s+N$, let $P(e,e')$
consist of positions $p\in\PP$ for which $[s+p,s+N+p)$ is one small
periodic block. Take the set empty unless $e$ is a bridge. Whenever
such a block starts at $s+p$ it forces a bridge, since the whole head of
searches is on that small template, all nearby head exceptions are
absent, the base is $s$, and the episode ends at $s+N$. Every bridge
acts by $L_{s,s+N}$ with zero translation. In fact even if its
disagreement were moved to the band for \eqref{eq:two}, each possible
family 2 receiver would be middle. Here $I>2\max\PP$ puts all the
displaced last boundaries past the start of the periodic suffix.

Suppose a cut at $s+p$ passes $j$ such blocks, reaching $t+p$ for
$t=s+jN$. For $p$ in interval $i$ define
\begin{equation}\label{eq:extend}
 a_l(p)=
 \begin{cases}
 T_{s+\beta_{l-1},s+\beta_l},&l<i,\\
 T_{s+\beta_{i-1},t+\beta_i},&l=i,\\
 T_{t+\beta_{l-1},t+\beta_l},&l>i.
 \end{cases}
\end{equation}

\begin{lemma}[Uniqueness of the extended tuple]\label{lem:tuple}
If all positions are farther than $D'=2d_0^2+2|M|d_0$ from the ends
of their own intervals, \eqref{eq:extend} is independent of the
feasible position $p$. Its product is $T_{s,t+I}$.
\end{lemma}
\begin{proof}
Only two positions $p<p'$ in different intervals $i<i'$ need
comparison. For $j>0$, the two strings of blocks interlace. In each
step the two blocks overlap on $N-(p'-p)$ letters, and the later
block overlaps the next earlier-offset block on $p'-p$ letters.
Both lengths exceed $d_0^2$, giving one continuation on
$[s+p,t+p')$. Middle coordinates therefore agree letter for letter.
In interval $i$ the suffix after $p$ has at least $|M|$ periods,
so appending $jN$ letters of this continuation preserves the product
by \eqref{eq:power}. In interval $i'$ use the prefix before $p'$
and prepend $jN$ letters. The other coordinates coincide and the
product formula follows by concatenation.
\end{proof}

Start with an empty record. On passing from $e$ to $e'$ start the
set $P(e,e')$ if the record is empty, except that a completely pure
small bridge leaves the empty record empty. With a nonempty record
intersect its set with $P(e,e')$, clearing the record if the
intersection is empty, without starting a new one at that step.
Store the initial episode's early interval products and the products
from each of its early boundaries to the current start. The latter
are updated by right multiplication. The effective tuple at the current
episode is \eqref{eq:extend} from the record start, or the actual
tuple for an empty record. The set of feasible positions is exactly
the intersection used by the rule.

An early sender is allowed only with empty incoming record.
If a cut from it crosses small blocks at offset $p$, that position
remains feasible once a record opens. A completely pure initial
bridge omitted by the rule has no effect on \eqref{eq:extend} because
the next prefix up to $p$ agrees with the same template, so preceding
complete coordinates are unchanged, and at least $|M|$ turns occur
before $p$ in its own interval. Equation~\eqref{eq:power} absorbs the
omitted $N$ letters there. This argument can be repeated.
Consequently the effective tuple is the one from the actual sending
origin. On a correct decoding only the universally quantified
coordinate has changed. On a different decoding its total product
makes the subtracted term in \eqref{eq:one} or \eqref{eq:two} exactly
the action from the sending origin on $X_p$. This is why it is
important to extend a coordinate even for a noninvertible action.

\subsection{A translation at a later disagreement}\label{sec:late}

There is one additional term in \eqref{eq:innerupdate}. Consider a
restart without $H_s$ or contact, other than a bridge, which follows
its seed continuation through $v+N$, $v=s^*$. Find the first subsequent
disagreement $q$ in $w$. If
\begin{equation}\label{eq:late}
 q=v+jN+r,\qquad j\ge1,\qquad T_{\res r{B_e}}\le r<R,
\end{equation}
add to the translation at the episode containing $q$ the value of
\eqref{eq:two} (possibly zero) for the initial head with this
disagreement advanced by $jN$ letters. Use its effective tuple and
the actual letters from $q$ onwards. The advanced episode still
belongs to $\cl$. No other case adds a term.

To check this prescription, the intermediate episodes start at
$v+N,\ldots,v+(j-1)N$ and are pure standard restarts of length $N$.
The episode at $v+jN$ is also standard and belongs to $\cl$.
It has no contact and its own \eqref{eq:two} is zero, since all
neighboring family 2 candidates in this band are middle. The same
observation applied to any intermediate head shows that at most one
nonzero term is sent to this disagreement.

To see why this is the whole range of the correction, write
$r=\res{q-v}N$. The only use of an advanced disagreement is to
evaluate \eqref{eq:two} on a restart with the original head.
By Section~\ref{sec:trans} the pair in that formula requires
$r\ge T_{\res r{B_e}}$ and $r<N-19\Pi+H+2U_*<R$.
In particular a disagreement in the next head needs no such
evaluation. We use the letters of that head to classify the next
episode. This completes the definition of the translations on $w$.

At a true episode boundary call a nonzero term of \eqref{eq:late}
\emph{pending} if its source precedes the boundary and its target
episode starts at or after it. We prove that no term is pending
between successive transmissions. This is an invariant of the proof,
so the tests need no lookahead to check it.

\section{Decoding inside a long periodic part}\label{sec:deep}

\subsection{Sending and receiving positions}
There is a common finite list of deep indices $i$, with offsets
$0.28N<P_i<0.30N$ depending on the template. Each index carries a
message, with many copies of every message. The cut is at $v+P_i$.
Here and below, a deep sender requires $\eta$ absent, $H_s$ false,
and the actual continuation from the seed up to the cut. It chooses
the following base by head data alone.
\begin{table}[H]
\centering
\caption{The base and compensations for a deep sender.}
\begin{tabular}{@{}llll@{}}
\toprule
Head & $v$ & clock correction $\delta_i$ & rounding data $(a_i,u_i)$\\
\midrule
No contact & $s^*$ & $0$ & $(0,0)$\\
Unmarked contact & $h^*$ & $h-s$ & $(h-s,0)$\\
Marked contact & $v_h$ & $0$ & $(h-s,\res{m-h}{B_e})$\\
\bottomrule
\end{tabular}
\end{table}
In the last row $m$ is the marker at $h$ and the sender checks
agreement of the second seed with the continuation. The phase at
$v+P_i$ is legal. An additional copy of the first row, called a
middle sender, requires a near phase at $s$ and purity all the way
from $s+I$ to the cut. A sender cannot yet know how far its
continuation lasts. All these tests apply also to proposed sends
from episodes for which no deep cut is needed.

The receiver starts at $k$. It requires a legal phase continuing
for at least $G$ letters, where $G>100(\Pi+U_*+M_0+R_*+I)$ also
dominates the head and the rounding tolerances below. It reads to
the first disagreement $q$, taking the word end in its absence.
For now suppose any intervening $Z_0$ blocks and this receiver
start on the continuation of the sender, so that
$k=v+P_i+jN$. Section~\ref{sec:cross} proves this requirement for
every successful deep transmission.

Choose a tolerance $E_*$ larger than the fixed head span plus
$3U_*+4H+w$, and put $D_*=3E_*+3U_*$.
For every index $l$ set $z_l=\res{q-k+P_l}N$. Keep $l$ if
it satisfies at least one condition in the list
\begin{equation}\label{eq:filter}
 \dd{z_l}N\le G,\qquad
 \dd{z_l}\ell\le D_*,\qquad
 \varphi(\bq-k+P_l+a-L)\in\W\quad\text{for some }a\in\{0,\delta_l\}.
\end{equation}
If the adjustment window is unavailable, include every
$\bq=q+b$, $0\le b\le K$, in the clock test. Require a unique retained
index. Also exclude potential early senders as in
Section~\ref{sec:cross}.

\begin{lemma}\label{lem:keep}
Within $W$ the index of the actual deep sender survives
\eqref{eq:filter} under the continuation assumption.
\end{lemma}
\begin{proof}
If the first episode is in $\ex$, its disagreement is inside the
episode and before $v+N$, so no block fits. The head condition has
been excluded. A bad clock can therefore only arise from absence of
$\zeta$, which precludes a marked contact. Since $n\mid\alpha$,
$q-s\equiv q-v+\delta_i\bmod n$ in the first two rows. An endpoint
fault has $\dd{q-s^*}\ell\le w+U_*$. The difference $v-s^*$ is small
modulo $\ell$ even in the marked row, since
$v-h\equiv m-h-u_i\ell+\alpha_{v_0}\bmod\Pi$, with the displacement
zero if no template was used. Thus the second test covers the fault.

In a restart, disagreement before its end lies within $G$ of $v+N$
by the restart threshold and the bound on the base change. Otherwise
the next start is $v+N$, and as long as the continuation persists
through whole episodes they are standard restarts of length $N$.
If the disagreement is farther than $G$ from the grid $v+N\Z$, its
episode starts on this grid with a completely pure head. It is in
$\ex$ by membership in $W$ and the threshold rule. Only a clock
or endpoint fault is possible, now with zero compensation.
An uninterrupted continuation to the word end gives residue zero.
Since $n,\ell\mid N$, all these tests are unchanged by intervening
blocks.
\end{proof}

\subsection{Where the receiver stops}\label{sec:stop}
After decoding $i$ put $r=q-k+P_i$, $v'=k-P_i$.
Without a disagreement accept only at the actual word end with $r=N$.
Otherwise use the following two rules.
\begin{enumerate}
\item For $r<N$, in the first two rows require
\begin{equation}\label{eq:stop}
 r+v-s^*\ \ge\ T_{\res{r+v-s^*}{B_e}}.
\end{equation}
In the marked row require $r\ge N-19\Pi$. Stop at $q+15\Pi$ if $r<R$
and at $v'+N$ otherwise. A middle sender may also use the case
$0.65N\le r<T_{\res r{B_e}}$, stopping at the end in
\eqref{eq:ends} for base $v'$ and distance $r$.
\item For $N\le r<2N+4\Pi$ read to $s_1=v'+N$ and absorb one
complete further episode of $D$ containing the disagreement. If
$q-s_1\le G$, allow absorption only for $\ex$ or for $\cl$ with $H_{s_1}$
true. In this short range also allow stopping at $s_1$ provided a
deep or middle sender immediately follows in the same ordinary
factor. Its prefix then supplies the disagreement and adjustment
window. Reject all other distances.
\end{enumerate}

\begin{lemma}\label{lem:stop}
Under the continuation assumption the stopping rules return to an
actual episode boundary. For every restart with $H_s$ false, marked
exception and middle episode the required kind of sender can reach
such a boundary, subject to the index tests.
\end{lemma}
\begin{proof}
For $j=0$ the unmarked and no-contact tests \eqref{eq:stop} are
exactly the restart test. The extra middle option verifies a true
middle episode by the sender's purity and the ambient domain $W$.
In the marked row every restart and marked exception passes, by
Lemma~\ref{lem:tails}. Conversely a passing episode in $\ex$ has
$q-s^*\ge N-22\Pi-\ell/10$. It has a good $\zeta$ clock, and the
only remaining endpoint fault this far out is the $T_u$ fault. It
is therefore a marked exception with end $q+15\Pi$.

For $j>0$ the current episode starts at $v'$ on the standard phase.
When \eqref{eq:stop} passes, $r\ge N-20\Pi-H-2U_*$, so even a
current $\reg$ episode uses the common end $q+15\Pi$ and is middle.
In the marked row $r\ge N-19\Pi$ forces a restart. The middle option
uses the exact distance from $v'$. In the second rule the episode
through $v'+N$ is complete and the additional episode is checked
directly. The word-end case follows from the same grid.

For coverage on a restart, take $j$ maximal with
$q-(v+P_i+jN)\ge G$. It exists since $N$ dominates $G$, and gives
$r<N+P_i+G$. At the uninterrupted word end this gives $r=N$.
If $r<N$ and the first rule fails then $j>0$. Use one fewer block,
increasing $r$ by $N$. The disagreement lies in the following episode.
Indeed, at a standard start an early disagreement in the head is inside it,
and beyond the head a disagreement before distance $N$ lies inside
by \eqref{eq:ends} and \eqref{eq:restart}. The latter observation
also covers the original case $r\ge N$ since $r-N<P_i+G$ then.
For a short overrun absorb the next episode if it requires an early
cut, otherwise continue with its deep or middle sender. For a marked
exception or middle episode take $j=0$ directly.
\end{proof}

\subsection{The finite message}\label{sec:message}

We give the data carried by the index and verify that their number
can be bounded before choosing the terminal spacing, clock, $N$ or
template periods. Comparisons in this subsection refer to the head
at the sending origin.

\paragraph{Distances.}
The receiver knows the template and the phase at $v$ by stepping back
$P_i$, since $p\mid N$. To recover $v-s^*$ for an unmarked contact or
the relative bases of nearby unmarked origins, the following device
suffices. With $A=nB_e$ and $P=\operatorname{lcm}(A,p)$ first
normalize every phase by a displacement in $(-U_0-P,-U_0]$,
including standard phases. Relative to the base origin, at shift $d$
the change of displacement is congruent modulo $P$ to the unique
$e_d\in[0,P)$ satisfying
\[
 A\mid e_d,\qquad e_d\equiv
 \gamma_{\theta+d}-\gamma_\theta-d\pmod p ,
\]
where the subscripts are reduced modulo $\gcd(B_e,p)$.
The provisional displacement thus changes by $e_d$ or $e_d-P$.
Send one bit per shift recording the choice. Flag the standard
phases as well. At each such phase the provisional displacement is the
unique multiple of $P$ in that interval and is replaced by zero.
This determines all differences. For the unmarked row use $h$ as
origin and include $s-h$ among the shifts. Small templates require
no bits. The marked row never needs $v-s^*$ exactly.

\paragraph{Selection at an advanced disagreement.}
Only the no-contact row needs to recover \eqref{eq:two}.
Transmit on $4\Delta$ the head predicates, presence of $\eta,\zeta$,
family 1 selections and contact data where needed, and the stability
and residue scores of marker references. For candidate receivers on
$\Delta$ also send the near-phase and purity tests from their
respective $I$ boundaries to the cut. For an origin $s+d$ without
$\eta$ the advanced distance from its normalized base is
\[
 r-d-(\alpha_{s+d}-\alpha_s).
\]
This determines the class and endpoint faults. With $\zeta$ present
the clock fault is already included in the head predicate. Otherwise
the adjusted clock is $\varphi(r-d+\delta(c,c')-L)$, since
$n\mid\alpha_s$. For a reference score using the disagreement the
residue is $\res{r+\alpha_s-d}{2H+1}$, so send
$\alpha_s\bmod(2H+1)$. Thus family 2
selection and all exclusions for \eqref{eq:two} are recovered. The
purity flags extend to the same disagreement since the seeds agree.
Whenever \eqref{eq:two} is possible there is room after $q$ for all
adjustments. The above finite list contains no absolute marker
offset or period.

\paragraph{State fields.}
For a contact send the vector
\begin{equation}\label{eq:sent}
 xB_s+Y_{p'}-X_p B_s^\eff .
\end{equation}
Otherwise send $xL_{s,u_0}$, taking $u_0=v+40\Pi$ also for middle
senders. Include the corresponding products through $u_0$ with the
effective early product, so the receiver can apply \eqref{eq:two}
for any $X_p$. For a contact the receiver applies $S_\rho$ at the
corresponding point $u_0'=v'+40\Pi$ when the first stopping rule
uses the common tail. In the no-contact case it applies the correction
\eqref{eq:two} if required at the end. For the extra middle option
it computes the outer correction of the episode completed from $v'$
on the standard phase and applies it at $u_0'$. In each case the
letters from $u_0'$ to $k$ are supplied by extrapolation backwards.
For the second stopping rule use the state for a full continuation to
$s_1$ and process the extra episode by its own rule, including the
delayed term of Section~\ref{sec:late} if applicable. If this term
is possible use $q-s_1$ in place of $r$ in the selection computation.

\paragraph{Record fields.}
Write $k_0=v+P_i$ for the sending cut. On a small template let $S_0$
consist of the offsets $p'\in\PP$ for which $[s+p',k_0)$ agrees with
the continuation. On a large template put $S_0=\varnothing$.
The sender forms a provisional set $S_-$ by the following rule.
\begin{itemize}
\item With an incoming record of feasible set $S$, put $S_-=S\cap S_0$
and retain its initial episode.
\item With no incoming record, put $S_-=S_0$ and use the current
episode as initial, except that $S_-=\varnothing$ if $[s,k_0)$ is
entirely on the small template.
\end{itemize}
If $S_-$ is empty send just that fact in the record field. Otherwise
send $S_-$, the early products of the initial episode, and the products
$m_l$ from its early boundaries to $k_0$. For an existing record
the latter are obtained by multiplying its stored products by
$T_{s,k_0}$. None of these fields specifies an absolute position.
For coverage all required senders are pure from the seed past every
copy of the cut. Hence the sets and the test from $s$ are copy-independent.
The $m_l$ are also copy-independent by \eqref{eq:power}, since the
offsets $P_i$ agree modulo $p\ttt$ for a template of period $p$ and
the final pure part already contains $|M|$ turns.

Only the second stopping rule needs a record at $s_1=v'+N$.
There the receiver keeps
\begin{equation}\label{eq:recordjoin}
 S_+=\{p'\in S_-:[s_1,s_1+p')\text{ agrees with the continuation
 from }k\}.
\end{equation}
If this is nonempty it keeps the initial early products and uses
$m_l T_{k,s_1}$ for the new boundary products. Otherwise it clears
the record. The new prefix is read either in the absorbed episode
or in the next sender of the same ordinary factor. This rule
uses no information about the number $j$ of intervening blocks.

\paragraph{The stopping cases.}
Table~\ref{tab:stop} compares the receiver's calculation with the
actual parsing. The split into $j=0$ and $j>0$ is for verification
only. The correction column lists the operations still needed after
the state fields have been formed. In particular, for a contact the
sender has already included the translation in \eqref{eq:sent}.

\begin{table}[H]
\centering
\caption{State and record at the end of a deep transmission.}
\label{tab:stop}
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lllll@{}}
\toprule
Case & Blocks & Last episode & Correction at reception & Record\\
\midrule
\multicolumn{5}{@{}l}{\emph{Disagreement with $r<N$, after passing the first stopping rule}}\\
\addlinespace[2pt]
Unmarked contact & $j=0$ & $\cl$ & $S_\rho$ from \eqref{eq:tail} & Empty\\
 & $j>0$ & $\cl$ or middle & $S_\rho$ from last episode & Empty\\
Marked contact & $j=0$ & $\cl$ or marked exception & None & Empty\\
 & $j>0$ & $\cl$ & None & Empty\\
No contact, \eqref{eq:stop} & $j=0$ & $\cl$ & Local \eqref{eq:two} & Empty\\
 & $j>0$ & $\cl$ & Delayed \eqref{eq:two} via \eqref{eq:late} & Empty\\
Extra middle case & $j=0$ & Middle & Standard completion & Empty\\
 & $j>0$ & Middle & Actual outer lift & Empty\\
\midrule
\multicolumn{5}{@{}l}{\emph{All head types, $r\ge N$}}\\
\addlinespace[2pt]
Absorb next & Any & $\cl$ or $\ex$ & Next update, possibly \eqref{eq:late} & Empty\\
Stop at $s_1$ & Any & $\cl$ & None & \eqref{eq:recordjoin}\\
Word end, $r=N$ & Any & $\cl$ & None & End\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Consistency under insertion]\label{lem:consistency}
Suppose a deep sender starts at a true boundary with the correct
record and no pending term. Under the continuation assumption, a
successful decoding computes \eqref{eq:innerupdate} to the stopping
boundary, gives the record there and leaves no term pending.
\end{lemma}
\begin{proof}
If $j>0$, the first episode extends through $v+N$ and every intervening
full standard episode acts linearly. Between $u_0$ and the cut there
are more than $|M|$ turns. Inserting $jN$ letters preserves the product
from $u_0$ to the cut by \eqref{eq:power}. It also preserves the effect
of a shear moved from $u_0$ to $u_0'$. Indeed, for any $(a,z)$ the additional
first component at the cut is $z\rho T_{u_0',k}=z\rho T_{u_0,k}$,
and the last component stays $z$.

For a contact, with $j=0$ the prescribed output is \eqref{eq:sent}
followed by the common tail. For $j>0$ the initial full episode
has $\rho=0$. If $j>0$ and the first rule ends a contact transmission
in $\reg$, the contact is unmarked. The last episode is middle and agrees
with the standard completion from $v'$ in Section~\ref{sec:states},
so its lift supplies precisely $S_\rho$ at $u_0'$. A final standard
restart has $\rho=0$. For a marked contact $r\ge N-19\Pi$ exceeds
every $T_u$, giving $\rho=0$ even at $j=0$. Both kinds of contact
are excluded as sources in \eqref{eq:late}.

With no contact $v=s^*$, so \eqref{eq:stop} reads
$r\ge T_{\res r{B_e}}$. For $j=0$ this is the original restart
threshold and the receiver uses the local \eqref{eq:two}. For $j>0$
it is exactly the threshold at the actual standard start $v'$.
That restart has zero local correction. If $r<R$, the receiver's
evaluation of \eqref{eq:two} on the original head with the advanced
disagreement is the term of \eqref{eq:late}. For a bridge it vanishes
by Section~\ref{sec:record}. For $r\ge R$ the bound in
Section~\ref{sec:trans} rules out the pair in \eqref{eq:two}.
These statements include a middle sender
that uses \eqref{eq:stop}.

In the extra middle case with $j=0$, purity from $s+I$ makes the
predictions correct, so the diagonal correction vanishes. For an unequal edge
the clock is unchanged and
\[
 C_0 T_{s+I,d_e}=T^{\rm ext}_{s^*+I,d_e},
\]
where the right side uses the extrapolated letters. The common end
fixes $d_e$. Formula~\eqref{eq:unequal} therefore gives the completed
correction even if eligibility at the two phases differs. For $j>0$
the completed episode is the actual last one.

If $r\ge N$ the first part is a full continuation. When absorbing
another episode we apply its own update, adding \eqref{eq:late} only
for a source without contact and with $r-N=q-s_1$ in the indicated
range. Stopping at a short overrun leaves no delayed term
because $q-s_1\le G$. At the word end there is no disagreement term.

For the second stopping rule, a nonempty $S_0$ forces $v=s$.
Indeed all nearby head tests then lie on a small template, so no
contact exists and normalization has displacement zero. Up to $v+N$
the continuation persists. Thus $S_0$ tests exactly the part of
$P(e,e')$ on the first episode, and the test from $s$ detects a
completely pure bridge. When $j=0$, \eqref{eq:recordjoin} supplies
the part on the next episode. When $j>0$, all the prefixes tested at
the intervening joins agree with the continuation. Each intervening
episode is completely pure, so the sequential rule retains $S_-$,
including when it is empty. The only remaining intersection is
\eqref{eq:recordjoin}. For each retained product $m_l$, the $jN$
letters between $k_0$ and $k$ are absorbed by \eqref{eq:power}.
For a large template the first episode cannot be a bridge, so
even a nonempty incoming record clears at its end.

A disagreement inside an episode after its seed prevents it from being
a bridge or sending a delayed term. An extra episode read on a short
overrun is either in $\ex$ or has $H_{s_1}$ true, with the same consequences.
For a longer overrun the seed is already on the continuation and the
disagreement is inside the extra episode. If the receiver stops at
$s_1$ with a short overrun, the next deep prefix in the same factor
reads beyond $s_1+G+R_*$ and provides the whole new early prefix.
It can perform the record intersection and start the next computation.
Consequently, for a transmission that sees a disagreement, every
consumed episode that can send a delayed term either targets this
disagreement or sends zero. Indeed the episodes before it follow the
same continuation through their respective ends. The episode containing
it cannot send a term by the cases just checked. The only stop before
consuming the disagreement is a short overrun, for which the residue
is at most $G$ and \eqref{eq:late} does not apply. With uninterrupted
continuation to the word end there is no target. No term remains pending.
\end{proof}

\section{Separating the cuts}\label{sec:cross}

We verify the continuation assumption and exclude cross-pairings.
Here are the spacing properties used in the proof. Their simultaneous
realization is given in Section~\ref{sec:parameters}.
\begin{enumerate}[label=(\roman*)]
\item The $P_i$ are mutually separated, and their nonzero ordered
differences mutually separated, by more than $100G$ in circular
distance modulo $N$. In each list the same separation from zero
holds. Modulo $\ell$ the analogous separations exceed
$100(D_*+M_0+2R_*+I)$. The residues modulo $\ell,n$ do not depend
on the template.
\item The clock is good on $p+b-L$ and $P_i+a+b-L$ for
$p\in\PP$, $a\in\{0,\delta_i\}$ and $0\le b\le M_0+K$.
Here and below goodness of an integer refers to its image under
$\varphi$. For two distinct legal rotations of templates $c,c'$,
including distinct rotations of the same template, let $\lambda$ be
the common prefix length. The clock is also good on both lists
with $b=\lambda+\delta(c,c')$.
\item Lemma~\ref{lem:clock} applies to the shifts in the counts below,
with the multiplicities in Section~\ref{sec:params-clock}.
\end{enumerate}

\subsection{Two exclusions}
A deep receiver rejects if for any $p\in\PP$
\begin{equation}\label{eq:earlyveto}
 \dd{q-k+p}N\le2G\quad\text{or}\quad
 \dd{q-k+p}\ell\le D_*\quad\text{or}\quad
 \varphi(\bq-k+p-L)\in\W .
\end{equation}
Use the same convention on missing adjustment windows as in
\eqref{eq:filter}.

An early receiver at $k$ rejects a hit of the one-sided test of
Section~\ref{sec:params-early}. The remaining exclusions in this
paragraph apply only if the first $M_0$ letters have period below
$d_0$. Require a first disagreement $q$ from that continuation with
$q-k<0.66N$ and the entire adjustment window. The tests use $P_i$
modulo $n$ and modulo $\Pi=B_e\ell$. On all small templates $r_0=0$
and $P_i\equiv0\bmod B_e$ by Section~\ref{sec:parameters}. Together
with the fixed residue modulo $\ell$, this fixes $P_i$ modulo $\Pi$
since $\ell\equiv1\bmod B_e$. Thus both residues are independent of
the small template. For every deep index $i$ reject for a bad clock at
$\bq-k+P_i+a-L$ with $a\in\{0,\delta_i\}$. With $z=q-k+P_i$ reject
also if
\begin{equation}\label{eq:fine}
 \big\|z+a-(\res{z+a}{B_e}+b)\ell\big\|_\Pi\le D_*
 \qquad\text{for }(a,b)=(a_i,u_i)\ \text{or }(0,0).
\end{equation}

\begin{lemma}\label{lem:crossd}
A deep sender in $W$ can only be followed by blocks continuing its
template and phase and a deep receiver on that same continuation.
\end{lemma}
\begin{proof}
Consider the first join and then each join after a matching block.
At the first join the current episode either is a restart or belongs
to $\ex$ with $H_s$ false. In the latter case the actual disagreement
is before $v+N$ and after or at the cut, so a whole matching block
cannot fit. After any matching block the current start is standard
at $k-P_i$ with a pure head, since the previous restart reached
$v+N$ and the continuation has persisted through the new cut.
The same alternatives apply with zero compensation.

A restart still has more than $0.66N$ continuing letters after the
cut, by the positions and thresholds. In the other case either the
clock is bad at the adjusted disagreement or there is an endpoint
fault. In the clock case the marked row at the first join is impossible,
and the true clock uses $P_i+\delta_i$ initially or $P_i$ after
a block. By (ii) the disagreement cannot be within $M_0$ of the cut.
If a different legal rotation of length at least $2R_*$ followed,
we would have $q-k=\lambda<R_*$, and $[q,q+R_*)$ gives exactly its template
$c'$, contrary to (ii). For an endpoint fault,
$\dd{q-k+P_i}\ell\le D_*$ as in Lemma~\ref{lem:keep}, excluding both
short distances by (i). This proves agreement for each next block
or deep receiver.

An early receiver after at least $M_0$ continuing letters on a large
template fails the one-sided test. On a small template it fails the
length requirement for a restart, and for a clock fault it fails
the clock exclusion. For an endpoint fault we have
$\dd{q-s^*-\res{q-s^*}{B_e}\ell}\Pi\le w+U_*$ at the first join.
In the unmarked row $v-s^*\equiv h-s\bmod B_e$ with error from
$h-s$ at most $2U_*$. In the marked row $B_e\mid v-h$ and
$v-h\equiv m-h-u_i\ell+\alpha_{v_0}\bmod\Pi$. Substitution gives
\eqref{eq:fine}, because $|m-h|$ is bounded by the head span.
The no-contact and later joins use $(0,0)$. Thus an early receiver
is excluded in every case.
\end{proof}

\begin{lemma}\label{lem:crosse}
An early sender in $W$ at offset $p$ can only reach an early receiver.
Each intervening block is small and advances the true start by $N$,
keeping the offset $p$.
\end{lemma}
\begin{proof}
Small blocks have the stated property by Section~\ref{sec:record}.
Suppose a first large block occurs at $s+p$ starting in phase
$\gamma_\theta+r_0$. The head at $s$ has phase $\gamma_\theta+r_0-p$,
nonstandard and free of head exceptions even at shifts in $\Delta$.
Thus it has no contact, and is a restart with base $s-U$,
$U_0\le U\le U_*$, $nB_e\mid U$. Its end is $s-U+N$, since it
continues at least until $s+p+N$. After the block the new cut lies
$U+p$ past that actual standard start. All head windows are now
before the cut.

If disagreement occurs within $M_0$ letters of this cut, or a
different legal rotation of length at least $2R_*$ follows, its
distance from the new start is $r=U+p+b$, $0\le b\le M_0$ or
$b=\lambda$. This gives a true $\reg$ episode with good clock by
(ii). We have $w<r<\ell-w-U_*$. Thus at residue
zero the one-sided bound at a standard phase applies and at other
residues the shifted rounding bands are farther away. This contradicts
membership in $W$. Thus a further block must continue on the same
phase, keeping the displacement $U+p$, and an early receiver is
excluded by the one-sided test.

In all cases consider a proposed deep receiver at $k$ after the
early sender, with zero or more blocks. With no large block the
start is $k-p$ and the next $G$ letters are on the receiver's legal
continuation. The head is therefore pure there with no neighboring
head exceptions by property (a) in Section~\ref{sec:ends}. If the
template is large, the first normalization can shift the base by
$-U$ as above. With a previous large block the start is $k-p-U$,
already standard. Tracking the continuation as in
Lemma~\ref{lem:keep}, all further starts before the disagreement,
after at most one normalization, are separated by $N$. Thus
$q-k+p$ is within $2G$ of $N\Z$ at a near-boundary disagreement
or word end. Farther away the actual episode has pure head and
belongs to $\ex$. Its clock or endpoint fault triggers
\eqref{eq:earlyveto}, since the possible normalization is a multiple
of $n$ of magnitude at most $U_*$. This rules out a deep receiver,
hence also the first large block in any completed transmission.
\end{proof}

\subsection{Enough positions remain}\label{sec:loss}
For a required deep message the first disagreement (or word end)
is fixed across its copies. For actual index $i$ and false index $l$
the tested distance is $q-v+P_l-P_i$ modulo $N$. The first two
tests in \eqref{eq:filter} lose at most one ordered pair each, and
the clock loses at most $C_*$ pairs, even with all adjustments.
In \eqref{eq:earlyveto} the near-boundary and rounding tests each
lose at most one deep index since the early offsets span less than $I$.
The clock loses at most $C_*$ more. Thus $20(1+C_*)$ copies suffice.

For a required early position the one-sided test costs at most $g'$
positions. All small periodic prefixes of length $M_0$ at the
candidate cuts overlap on more than $d_0^2$ letters, so give the
same continuation and disagreement if present. If it lasts $0.66N$
past a cut, all controls are pure from $s+I$, which precludes $H_s$
and forces any $\ex$ episode to be middle. Thus the disagreement
and adjustment window are available for the required early receivers.
The clock exclusion costs at most $2C_*$ positions. Reducing
\eqref{eq:fine} modulo $\ell$ first leaves at most one deep index by
(i), including the small shifts $a$. For that index and each of
the two pairs $(a,b)$ the early offsets are distinct modulo $B_e$.
Their fine test centers are separated modulo $\Pi$ by at least
$\ell-I$, costing at most one position per pair. Together with
Lemma~\ref{lem:select}, $20(1+K_e+C_*+g')$ copies per kind,
reference and order suffice.

\section{Verification of the inner expression}\label{sec:verify}

We specify the finite languages in \eqref{eq:inner} by their
membership tests. An ordinary factor begins either at the word start
with state $x$ and empty record, or with a receiving test. It ends
either at the word end with state $y$, or with a sending test.
Use $P_x,J,Q_y$ for the three possibilities with at least one cut,
in that order from left to right in the expression. When both tests
occur, concatenate the receiving and sending pieces with their
boundary states and records identified. In the short-overrun case
of Section~\ref{sec:stop} the two tests jointly verify the specified
window across their boundary. An early receiver always leaves the
empty record, since its last episode cannot be a bridge. An early
sender requires the empty record. All receiving tests include their
stopping conditions. End tests are made only in $Q_y$. In particular,
absence of disagreement at the end of a proper factor cannot certify
the word end. Limit each ordinary factor to $5N$ letters. The
receiving rules read at most the rest of one episode and one extra
episode after the blocks, with the indicated bounded lookahead into
a following sender. Thus this bound accommodates all the rules.
For a factor with neither cut use only $E_{xy}$.

\begin{prop}\label{prop:inner}
Equation \eqref{eq:inner} is the graph of the maps
\eqref{eq:innerupdate} on $W$.
\end{prop}
\begin{proof}
Fix $w\in W$ and its unique episode parsing. At each sending boundary
we maintain the actual state and record and the absence of pending
terms. Initially the state is $x$ and the record is empty. Take the
sender at the end of an ordinary factor, all following $Z_0$ blocks,
and the receiver beginning the next ordinary factor.

If it is an early sender, Lemma~\ref{lem:crosse} gives only
small blocks, and the record calculation of Lemma~\ref{lem:tuple}
applies. Lemma~\ref{lem:select} gives either the correct origin or
the unique pair accounted for by \eqref{eq:one} or \eqref{eq:two}.
The common ends and the certificate calculation of
Section~\ref{sec:trans} therefore give the actual output, including
the entire extended coordinate. The intervening bridges send no
delayed term. Neither does the last episode. On a true decoding
it is eligible, on a family 1 misalignment it has a contact, and
on a family 2 misalignment its disagreement is inside the episode
by Section~\ref{sec:trans}. Each case excludes a bridge as well,
so the outgoing record is empty.

In the deep case
Lemmas~\ref{lem:crossd}, \ref{lem:keep}, \ref{lem:stop} and
\ref{lem:consistency} give the actual index, stopping boundary, state
and record, with no term pending. The joint test at a short overrun supplies the record
before the next send. This proves the assertion inductively for
every accepting factorization.

Conversely use an early sender on family 1 and on nonmiddle family 2,
without inserting any blocks. Lemma~\ref{lem:table} gives a certificate
and Section~\ref{sec:loss} a surviving position. Use a middle sender
on middle episodes and the indicated deep sender on all remaining
restarts and marked exceptions. The same loss bounds and
Lemma~\ref{lem:stop} give a transmission. A nonempty record can reach
a new sending boundary only at a short overrun. There, if the next
episode needs an early cut, absorb it whole instead and clear the
record. Otherwise its deep sender accepts an incoming record.
Each transmission consumes at least one whole episode, and the
empty input is covered by $E_{xy}$. This proves existence.
\end{proof}

\section{Order of the choices}\label{sec:parameters}

We now check that the bounds in the construction can be met simultaneously.

\subsection{Early positions and phase choices}\label{sec:params-early}
Fix $M,\Sigma$, the two table dimensions, and the constants
$C_*,K_*,K_e$. The number of kinds of early positions before references,
orders and copies is fixed by listing the two families, interval,
vectors, products and all possible maps $\psi$. The number of reference
types is bounded in terms of $g$. For a large integer $a$ reserve
$n_0\le a$ positions distributed equally among kinds and references,
taking the largest such multiple. First give them compact offsets
\[
 p_i^0=10a(i+D i^2+D^2i^3+D^3i^4)+i,\qquad
 D=8n_0^4+1,\qquad 1\le i\le n_0 .
\]
A sum of four determines the four power sums by rounding and reading
digits without carries, hence the multiset by Newton's identities.
Group consecutive positions by interval. Choose $h_0>\max p_i^0+a$,
$B_e>100h_0$. Below we translate each group by a multiple of $B_e$.
Equality modulo $B_e$ of two elements of $2\Delta$ implies equality
for the compact differences as integers. Cancelling multisets by the
four-sum property gives equality of the translated differences too.
The same argument preserves the four-sum property itself.

For each $0\le j<B_e$ prepare
\[
 K_*(1+n_0^2+n_0^3+n_0^4)+1
\]
numbers $D_{j,v}\equiv j\bmod B_e$ and write $J_0$ for their total
number. First space $1+n_0J_0^2$ positive candidates $r_\nu$ by
more than $2h_0$, then place the $D_{j,v}$ beyond them, separated
by more than $2h_0+2\max r_\nu$. Thus all $D_{j,v}-r_\nu$ are
positive and mutually separated by more than $h_0$. Take
$d_0>\max D_{j,v}+3h_0$. Translate the groups to leave the margins
$D'$ of Lemma~\ref{lem:tuple} in every interval and take $I>2\max\PP$.
Take $H>10(I+\max D_{j,v}+a)$ and $B>2H$ divisible by $B_e$.
Every choice up to here can be made polynomial in $a$. Thus the
$O(K_e^2\log(2H+2))$ orders in Lemma~\ref{lem:select} with the stated
numbers of copies fit in the reserved positions. Extra positions may
duplicate existing data.

Take a marker rule of spacing $d_0$ and shift its window to use
only letters to the right of the tested position. Write $U_1$ for
this predicate. Every two-sided word of least period $p\ge d_0$ has
a hit, for otherwise the overlapping seeds give a smaller global
period. Choose $M_0>I+d_0^2$ also greater than $\max D_{j,v}$ plus
its reading length. The one-sided rejection at $k$ tests for any
hit of $U_1$ at
\[
                     k+D_{j,v}-r_\nu
\]
over all the prepared choices. As $k$ runs over the early offsets
of a single interval, all tested points are distinct and span less
than $d_0$. Thus at most one position per interval is rejected.

For each large period $p$ choose $r_0$ from the $r_\nu$ avoiding
all residues $p'+D_{j,v}-D_{j',v'}$ modulo $p$ with $p'\in\PP$.
There are enough candidates since their span is below $p$.
On each such template choose a hit $m_c$ of $U_1$, and for each
$\theta\bmod\gcd(p,B_e)$ take
\[
 \gamma_\theta=m_c-D_{j,v}\pmod p,\qquad
 j=\res{m_c-\theta}{\gcd(p,B_e)}.
\]
Then the legal phases trigger the rejection, and subtracting an
early offset from one never gives a standard phase. Choose $v$ once
the local searches are set. For each shift in $2\Delta$ or
$r_0-\PP+\Delta$, Lemma~\ref{lem:local} excludes at most $K_*$
choices, since the candidate origins on the same pure word fit in
the range $2H$ and are distinct modulo $B$. The number prepared
ensures property (a). Take $r_0=0$ on small templates.

\subsection{Lists for the clock}\label{sec:params-clock}

Enumerate the formal outer tags in Section~\ref{sec:outermap},
which use only the fixed algebraic data, roles, flags and $u<B$.
Enumerate the deep messages of Section~\ref{sec:message}, including
middle flags, the three base types, displacements in $\Delta$,
residues modulo $B_e,2H+1$, and the finite lists of flags, states,
products and position sets. All list lengths have bounds at this
stage. Prepare the stated copies. Each index has fixed $\delta_i$.
There are at most $R_0'=\max(d_0,B_e)$ legal rotations of any
template. Choose
\[
 K>(R_0')^2(n_0+2)C_*,\qquad
 t_i=R_{\rm sep}3^i,\qquad R_{\rm sep}>100(H+M_0+K+1).
\]
In Lemma~\ref{lem:clock} take $\mathcal A$ to include $[-H,H]$ and
both signs of the integers
below for $p'\in\PP$, $a\in\{0,\delta_i\}$ and $0\le b\le K$.
\[
 p'+b,\quad t_i+a+b,\quad t_i+a-t_j+b\ (i\ne j),\quad
 t_i+a-p',\quad p'-t_i+b .
\]
Take $\mathcal O$ to contain $p'+[0,M_0+K]$ and
$t_i+a+[0,M_0+K]$, all positive. We will have
$P_i\equiv t_i\bmod n$ and $n\mid L$.

Within the difference list $t_i+a-t_j+b$ each integer determines
the ordered pair. Removing the small remainder lets us use the 3-adic
valuation of $3^i-3^j$ to identify the smaller index. The sign and
magnitude give the other. A single-index list likewise determines
its deep index. In $t_i+a-p'$ an integer gives at most two early
offsets. These are exactly the multiplicities used in
Section~\ref{sec:loss}.

Once the final clock and rotations are fixed, choose $\delta(c,c')$
for each ordered template pair. For each possible common prefix
length $\lambda$ of distinct legal rotations, apply the translate
bound at $\varphi(\lambda)$ to $p'+b,t_i+a+b$. Each bad integer
can forbid at most $n_0+2$ choices of $b$. At most $(R_0')^2$ lengths
occur, so some $b\in[0,K]$ works for all of them. This proves
property (ii) of Section~\ref{sec:cross}, including changes of phase
on the same template.

\subsection{Search windows, bases and lengths}
Apply Lemma~\ref{lem:clock} and the successive grid approximations
following it, in this order.
\begin{enumerate}
\item Obtain a net of step $B$, set $w_0$ to bound its span and
choose the $l_u$, $d$ and $d_A\ge d$ as in Section~\ref{sec:local}.
Take the ordinary marker rule with any seed length $>3d^2$.
\item Obtain nets of steps $p\ttt B$ for $1\le p<d_A$. Choose the
ordinary lag, $E_d$ and $h_u$ in that order, using multiples of $B$
for the offsets. Choose the left reference seed long enough for
its periodic role. This bounds $w_1$.
\item Choose $S,d_B$ as in Section~\ref{sec:local}, enlarging $d_B$
to accommodate also the left offsets for the additional search.
Obtain nets of steps $p\ttt B$ up to $p<d_B$. Repeat the lag and
extension choices for the additional search. Place the left reference,
ordinary searches alternating with main roles, and the right reference
with its additional search, in that order. Use centers at multiples
of $B$ with gaps exceeding all required radii, cut spans, extensions
and displaced reads. The periodic role for each ordinary search lies
before the next main role. The right reference window lies after all
the preceding roles. This fixes $\HH$ and $w$.
\item Fix $S_\bullet,d_\bullet,K_\bullet$ and the terminal marker rule.
Make the final grid approximation with prime denominators exceeding
$d_\bullet,B,\ttt$ and the diameter of the clock lists.
This determines $n$. Choose $L$ a multiple of $n$ large enough that
even displaced local searches and reference tests occur after the
prediction window. Place the terminal center so that all its reads
for \eqref{eq:hyp} follow all outer cuts. Place the second seeds after
all neighboring original seeds. All search windows, including those
on $4\Delta$, now have a common finite head bound.
\end{enumerate}

Choose the phases and adjustments as above, then $U_0,U_*,E_*,D_*$.
For the residues of the deep offsets modulo $\ell$, take another list
of powers of three scaled by more than $100(D_*+M_0+2R_*+I)$.
Take $\ell$ larger than a thousand times the sum of this list and
all previously fixed bounds, with
$\ell\equiv1\bmod nB\ttt d_\bullet!$. This ensures the required
circular separations. Set $\Pi=B_e\ell$, and fix $G$ as in
Section~\ref{sec:deep}, also larger than $100D_*$.

Finally take $N$ an arbitrarily large multiple of $n,\Pi,B$ and
every $p\ttt$ for $p<d_\bullet$. For each template impose on $P_i$
the specified residues modulo $n,\ell$ and residue $r_0$ modulo
$\operatorname{lcm}(B,p\ttt)$. The three moduli are pairwise coprime.
Choose distinct rationals $x_i\in(0.28,0.30)$ with distinct nonzero
ordered differences, by avoiding finitely many equalities at each
step. Put each $P_i$ within one congruence period of $x_iN$.
Taking $N$ sufficiently large enforces (i) of Section~\ref{sec:cross}
and makes the sum of the fixed bounds, $G$ and all congruence
periods less than $0.001N$.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:nf}]
The choices just made satisfy the hypotheses of
Lemmas~\ref{lem:outer} and~\ref{lem:guard} and
Proposition~\ref{prop:inner}. Apply Proposition~\ref{prop:reduce}.
\end{proof}

\begin{cor}\label{cor:one}
The universal height-one conjecture is equivalent to the assertion
$h_\Sigma(K^*)\le1$ whenever $K$ is the union of a finite language and finitely many languages of the form
\[
 u\bigl(D^*\cap A_1F^*B_1\cap A_2F^*B_2\bigr)v,
\]
where $u,v$ are words, the other sets are finite, and the same
$D,F$ may be required throughout the union, with $D$ a prefix code.
\end{cor}
\begin{proof}
In \eqref{eq:inner}, $J\cup Z_0$ is shared by all states. Either
both graph tests in affine recovery use the empty word, or both
use the nonempty branch, because senders and receivers have positive
length. The empty case contributes a finite language. For the
nonempty branch take $F=J\cup Z_0$ and distribute the finite
contexts as in Proposition~\ref{prop:reduce}. This is the only
outer star needed in \eqref{eq:outer}. The converse is immediate.
\end{proof}

For comparison, one sandwich alone satisfies
\[
 (AF^*B)^*=\unit\cup A(F\cup BA)^*B.
\]
Indeed one may split the middle product at each chosen $BA$.
In Corollary~\ref{cor:one} the two inner factorizations use the same
set $F$ but may put their boundaries in different places. The
intersection tests both on the same skipped word before the next
outer cut.

\section{Height one from recurrent powers}\label{sec:powers}

In this section reset the notation for lengths and codes. Fix a finite
set $\mathcal C$ of primitive nonempty words, no two cyclic shifts of
each other. A $\mathcal C$-interval is a factor of a two-sided repetition
of a member of $\mathcal C$.

\begin{theorem}\label{thm:powers}
For every morphism $T:\Sigma^*\to M$ into a finite monoid there is
a length $L'\ge1$ such that for every $B\ge1$ the languages
\[
 \{w:T(w)=a,\ \text{every length-$B$ factor of $w$ contains a
 length-$L'$ $\mathcal C$-interval}\}
\]
have height at most one for all $a\in M$.
\end{theorem}

\subsection{A cyclic sumset calculation}
For a finite binary vector space $V$ there are a cyclic group
$\Z/m\Z$, sets $A_x,B_y$ and a function $\gamma$ such that
\begin{equation}\label{eq:sum}
 j\in A_x+B_y\iff y=x+\gamma(j),\qquad 0\in A_0\cap B_0.
\end{equation}
For one bit use $\Z/d\Z\times\Z/n\Z$ with distinct odd primes
$d,n$, $n=2l-1\ge11$. The table specifies the second coordinate
by whether the first is zero. Intervals are inclusive.
\begin{table}[H]
\centering
\caption{One bit of cyclic addition. The two last rows give the partition.}
\begin{tabular}{@{}ccc@{}}
\toprule
Set & Zero & Nonzero\\
\midrule
$A_0$ & $\{0,2\}$ & $\{l+1\}$\\
$A_1$ & $\{l,l+2\}$ & $\{1\}$\\
$B_0$ & $[0,l-4]$ & $\{n-2\}$\\
$B_1$ & $[l,2l-4]$ & $\{n-1\}$\\
\midrule
$K_0$ & $[0,l-1]$ & $\{0,l-1\}\cup[l+1,n-2]$\\
$K_1$ & $[l,n-1]$ & $[1,l-2]\cup\{l,n-1\}$\\
\bottomrule
\end{tabular}
\end{table}
Adding the displayed intervals gives $A_i+B_j=K_{i+j\bmod2}$.
Indeed in the zero column take the union of zero-plus-zero and
nonzero-plus-nonzero, and in the nonzero column take both mixed
sums and nonzero-plus-nonzero, available because $d\ge3$.
The $K$ rows are complementary. Use a fresh pair of primes per bit
and the Chinese remainder theorem to obtain \eqref{eq:sum}.

For the given morphism use $V=\F^M$ with the right action of
Section~\ref{sec:target} and $\ttt=|M|!$.
For $c\in\mathcal C$ put $g=T(c)$. In $\Z/(\ttt m)\Z$ take
\[
 P_x^c=\ttt A_x,\qquad
 Q_y^c=\bigcup_{\substack{0\le r<\ttt,\ z\in V\\
 z g^{\ttt+r}=y}}(\ttt B_z+r).
\]
For $a=\ttt j+r\ge\ttt$, $0\le r<\ttt$, the equivalence becomes
\begin{equation}\label{eq:cyc}
 a\in P_x^c+Q_y^c\iff y=F_a^c(x):=(x+\gamma(j))g^{\ttt+r}.
\end{equation}
Its linear part is $g^a$ by \eqref{eq:power}, and
$0\in P_0^c\cap Q_0^c$. Lift all sets by inverse image to a common
multiple $N$ of $\ttt m$ as large as desired.

\subsection{Cores with aligned ends}
\begin{proof}[Proof of Theorem~\ref{thm:powers}]
The empty list gives a finite language. Otherwise put
$p=\max_{c\in\mathcal C}|c|$, $D=p^2$, and take $L>10D+p\ttt$,
$N\ge L$. Mark the maximal $\mathcal C$-intervals of length at least
$L$. Distinct ones overlap in fewer than $D$ letters by periodic
agreement, and in each there is a unique phase for the starts of
copies of its representative $c$. Call those positions aligned.

For consecutive marked intervals sharing an aligned position
(including a touching endpoint), take that position as their common
core boundary. There is at most one, since two would give an overlap
of a common period. At any remaining left or right end move inwards
by $D$ letters and then to the next aligned position in that direction.
The cores are disjoint and each is $c^a$ for $a\ge\ttt$.
Define a word map on $V$ by using $F_a^c$ on each core and ordinary
multiplication elsewhere.

An ordinary factor can start or end at a cut or an actual word end.
At a cut require at least $L$ letters of whole copies of the incident
representative on the visible side. Compute the marked intervals
and cores within the factor, replacing the outer core endpoint at
each cut by the cut itself. Require positive visible cores and,
for two cuts, distinct incident intervals. At an initial cut with
$q$ visible copies of the core, start after it with any $y$ satisfying
$q\in Q_y^c$. At a final cut with $s$ visible copies require
$s\in P_x^c$ for the state $x$ entering the core. Between these
tests apply the word map on complete cores and multiply the other
letters. At true ends use the designated initial or final state.
With a length bound below, let $E_{xy},U_x,H,V_y$ be the ordinary
languages with neither cut, final cut only, both cuts and initial cut
only, respectively. Use
\begin{equation}\label{eq:periodic}
 E_{xy}\cup U_x\left(H\cup\bigcup_{c\in\mathcal C}\{c^N\}\right)^* V_y .
\end{equation}

At a cut, identical representatives continue the same marked interval.
Different representatives meet at the common aligned boundary of
adjacent intervals, since a third between them would have length below
$2D$. Inside an ordinary factor the inward ends of its incident
intervals are actual ends. Any other marked interval crossing a cut
can appear on that side for fewer than $D$ letters, affecting only
the endpoint already replaced by the cut. Hence all interior core
boundaries and visible counts are correct. A core cut within a single
interval has at least $L$ letters of evidence on both sides, placing
the cut inside the core.

Follow a cut core from end to end. Its length in copies is
$s+jN+q$. At a shared boundary a missing left test can be supplied
by $s=0$ and input zero, a missing right test by $q=0$ and output
zero. Both are legitimate by the normalization in \eqref{eq:cyc},
so even two missing halves agree across the shared boundary.
Equation~\eqref{eq:cyc} proves soundness.

Take $L'>4D+2p(L+N)+2p$ and split each interval of length at least
$L'$. For its true input and output choose representatives $s,q$
in $[L,L+N-1]$ from \eqref{eq:cyc}. The remaining number of copies
is a nonnegative multiple of $N$. Between consecutive split intervals
the gap is less than $B$, as are the initial and terminal gaps, by
the window condition. Thus $B+4D+2p(L+N)$ bounds the necessary
ordinary factors. This gives completeness. Intersect \eqref{eq:periodic}
with the window condition, which forbids a finite list of factors
and is star-free. The two evaluations at $0,e_{1_M}$ recover $T$.
\end{proof}

\section{Height one for subsequence counts and nilpotent groups}\label{sec:nil}

Our second height-one result uses prefix codes in a different way.
Number the codewords in the unique parsing of a word of $P^*$ from
zero. Given $v=(v_1,\ldots,v_k)\in P^k$, let $N(v)$ count strictly
increasing choices of positions carrying those codewords.

\begin{theorem}\label{thm:sub}
For every finite prefix code $P\subseteq\Sigma^+$, every pattern $v$
and positive integer $m$, each fiber of $N(v)\bmod m$ on $P^*$ has
generalized star height at most one over $\Sigma$. Each chosen position
may in addition be required to lie in a specified residue class,
with independent moduli.
\end{theorem}

\begin{cor}\label{cor:nil}
Every language recognized by a finite nilpotent group has generalized
star height at most one. More generally, let $P$ be a finite prefix
code and $\sigma_0,\ldots,\sigma_{d-1}:P\to G$ arbitrary maps into a
finite nilpotent group. On $w=p_0\cdots p_{l-1}\in P^*$ each fiber of
\[
                  \prod_{j=0}^{l-1}\sigma_{\res jd}(p_j)
\]
has height at most one over the physical alphabet.
\end{cor}
\begin{proof}
Regard the parsed input as a word of pairs $(p_j,\res jd)$.
The characterization of Th\'erien recorded in
\cite[Theorem 2.2]{PST} expresses each group fiber on the pair
alphabet as a Boolean combination of congruences on counts of
scattered subwords. On $P^*$ these are precisely counts with position
constraints in Theorem~\ref{thm:sub}. Intersect with $P^*$ to take
relative complements. For the first assertion use the letters for
$P$ and $d=1$.
\end{proof}

The induction shortens a pattern by merging a run of a selected
codeword into the next different codeword. To ensure this operation
does not accumulate stars, we prove a synchronization statement for
all the successive codes.

\subsection{Codes with representatives}

A finite alphabet $A$ labels disjoint nonempty star-free languages
$R_a\subseteq\Sigma^+$ whose union is a prefix code. Fix a representative
$\bar a\in R_a$. For strings $w$ concatenate the languages and the
representatives to define $R_w,\bar w$. Call $w$ good if $\bar w$
is primitive, that is, not a proper power. For a finite prefix code
$B$ on $A$ we can use its words as labels with languages $R_b$.
The physical parsing is unique. We say a quantity is countable
modulo $m$ on this domain if all its residue fibers have height
at most one. Such quantities can be added, subtracted and multiplied
modulo $m$ using finite Boolean operations.

\begin{lemma}\label{lem:single}
Suppose $m\ge2$ and $R_w^*$ is star-free for every good string of
at most $m$ labels. The number of occurrences of each label is
countable modulo $m$.
\end{lemma}
\begin{proof}
For the union $P$ of all classes and a good label with class $R$,
write $D=P\setminus R$. Following \cite[Lemma 6.1]{PST}, test total
length in labels and the number of $D$-labels by
\[
 (P^m)^*P^j,\qquad R^*(DR^*)^t\big((DR^*)^m\big)^*
 \qquad(0\le j,t<m).
\]
Both have height at most one, so subtraction gives the desired count.

For a bad label $a$ parse into packets
\begin{equation}\label{eq:pack}
 a^m,\qquad a^i b\quad(0\le i<m,\ b\ne a)
\end{equation}
and a remainder $a^r$, $r<m$. This parsing is unique. At most one
packet ending in each fixed $b\ne a$ is bad. In fact $\bar a,\bar b$
form a binary prefix code. If $\bar b$ is a proper power, then
$\bar a^i\bar b$ is primitive for every $i>0$ by the
Lyndon--Sch\"utzenberger theorem \cite[Theorem 3]{HRS}, since
the two words do not commute. If $\bar b$ is primitive, at most one
positive $i$ fails by Holub, Ra\v{s}ka and Starosta
\cite[Theorem 7]{HRS}, according to which primitive lists of length at least two in a
binary code whose concatenations are proper powers belong to one
cyclic conjugacy class. The lists $a^i b$ are primitive with different
lengths.

Apply the first calculation to all good packets. If a positive
exponent has a bad packet, $b$ is good, and its count less the other
packets ending in $b$ gives the missing count. Weight by $i$, ignore
$a^m$, and add $r$. All calculations on complete packets extend by
concatenating the respective star-free remainder and taking a finite
union, by uniqueness.
\end{proof}

\subsection{Synchronization under repeated grouping}

Start at $A_0=\Sigma$ with singleton classes. Fix a common integer
cutoff $R\ge2$. At level $i$ take a finite prefix code $B_i$ on
$A_{i-1}$ with $|B_i|\ge2$ and $1\le |v|\le b_i$ for every $v\in B_i$. Choose
a good word $z_i\in B_i$ whose representative is not conjugate
(a cyclic shift) to any earlier $\bar z_j$. Group into words
\[
 z_i^r v,\quad r\ge0,\ v\in B_i\setminus\{z_i\},
 \qquad\text{labelled by }(\min(r,R),v)\in A_i .
\]
Use the least possible $r$ in the representative and expand recursively.
At each level the physical words still form a prefix code, with the
labels uniquely determined. Call a group with $r\ge R$ an overflow.
Set $M_0=1$ and $M_i=1+4b_i M_{i-1}$ in this section.

\begin{lemma}\label{lem:sync}
For $s$ such levels and $L\ge1$, if
$R>2M_s\max(L,b_1,\ldots,b_s)$, all label classes are star-free and
so is $R_w^*$ for every good word $w$ on $A_s$ with $|w|\le L$.
\end{lemma}

\begin{proof}
We use the star-free characterization by aperiodic finite automata
\cite[Theorem 3.1]{PST}. For a star-free prefix code $C$, it suffices
for star-freeness of $C^*$ that in every two-sided periodic parsing
into $C$-words, every period of the letter sequence preserves the
boundaries. Indeed, use an aperiodic deterministic automaton for $C$,
returning to the initial state whenever a word is completed. To
recognize $C^*$ distinguish this reset state from the other states
by making a separate initial copy, accepting only there. On repeating
a nonempty input block, if resets cease, aperiodicity stabilizes
the state at block ends. Otherwise the eventual periodic orbit gives
a two-sided periodic parsing. Translation by one block preserves the
resets by hypothesis, so the state after each block is the same by
determinism from the last reset. This excludes all nontrivial cycles
of every block transformation.

Induct on the depth. At depth zero the boundary criterion holds
for a primitive word. At the next level $R_{z_i}^*$ is star-free
by induction with length bound $\max(L,b_1,\ldots,b_s)$, so the
overflow class $R_{z_i}^R R_{z_i}^* R_v$ and every bounded class are
star-free. We check the criterion for $C=R_w$.

Compare a two-sided periodic parsing into $R_w$ with its shift by
a letter period that moves a whole-copy boundary off the set of
such boundaries. Both parsings and their expansions have a common
multiple period. A single shared boundary at any level synchronizes
that level by prefix uniqueness to the right and periodicity to
the left. Synchronization for $B_i$ implies it for $A_i$ since the
latter boundaries are precisely the ends of non-$z_i$ words.

Let $j$ be the highest synchronized $A_j$ level, at least zero.
Work in $A_j$ units. Canonical expansions down to $A_j$ preserve
the asserted primitivity and nonconjugacy, since substitution of
physical representatives preserves powers and conjugacies.
If no overflow is used above $j$, every copy of $w$ expands to the
same primitive word on $A_j$. Its repetition has a unique phase for
whole-copy boundaries, a contradiction. This includes $j=s$.
Otherwise every copy contains an overflow, since the expansion until
first encountering a cutoff label is determined by the labels.

From an overflow above $j$ take its first $R$ copies of $z_i$.
If they contain a lower overflow above $j$, continue inside it.
This gives $R$ consecutive canonical copies of a skipped word.
Among all such choices in both parsings take one with least
single-copy length $l$, and call its interval $J$ in the first
parsing. Thus $|J|=Rl$.

The second parsing has no complete overflow above $j$ inside $J$.
Otherwise descent gives $R$ canonical copies of length $l'\ge l$
there, with $Rl'\ge l+l'$. Two periodic words of periods $l,l'$
agreeing on $l+l'$ letters agree everywhere. Indeed the shorter-period
word agrees with its shift by the longer period over a whole shorter
period, and hence has the longer period too. Thus the primitive roots
are conjugate, forcing the same level $i$. The copies of this primitive
word start at its original boundaries. A common $B_i$ boundary would
synchronize $A_i$, contradicting maximality of $j$.

Each $A_i$ group in the second parsing overlaps $J$ in at most
$M_i l$ units. This holds at $j$. Inductively a $B_i$ word overlaps
in at most $b_iM_{i-1}l$ units. In a group $z_i^r v$ allow that
much for $v$ and for each of at most two partial end copies of $z_i$.
Any complete copies in $J$ are canonical by absence of complete
overflows. Their common length $l_i$ is at most $b_iM_{i-1}l$,
and their total length is less than $l+l_i$ by the same periodic
agreement argument. This gives $M_i l$ as claimed. Each copy of
$w$ consequently overlaps $J$ in at most $LM_s l$ units. Since
$Rl>2LM_s l$, a whole copy lies inside, with its overflow, a
contradiction.
\end{proof}

\begin{lemma}\label{lem:group}
At bounded depth suppose all $b_i$ and the maximum length $b$ of
a finite prefix code $B$ on $A_s$ are bounded by a polynomial in
$1+\log R$. For fixed $m$ there is a multiple $\ell$ of $m$, also
polynomially bounded in $1+\log R$, such that no nonempty sequence of
$B^\ell$-words has representative conjugate to any earlier $\bar z_i$.
\end{lemma}
\begin{proof}
For each two-sided repetition of $\bar z_i$ consider every physical
parsing into $B$-words that repeats after one copy of $\bar z_i$.
Record the number $q$ of completed $B$-words per period. There are
at most $b\prod_i b_i$ such parsings per repetition. Indeed the period
preserves each lower parsing by unique expansion. Given a lower
parsing there are at most $b_i$ choices for the first $B_i$ boundary
at or after the origin. This determines the parsing by periodicity,
and grouping the $z_i$ runs then has no choices. The last step has
at most $b$ choices.

Let $Q$ be the product of the recorded integers, or one for an empty
list. Since $q\le|\bar z_i|\le\prod_{j=1}^s (b_j(R+1))$, $\log Q$
is polynomially bounded in $1+\log R$. Some $u=O(1+\log Q)$ divides
none of the recorded integers. Indeed if every integer through $n$
divides some entry, $Q$ is divisible by $\operatorname{lcm}(1,\ldots,n)
\ge 2^n/(n+1)$, since each $\binom nk$ divides that least common
multiple by the prime-power valuation formula for factorials.
Take $\ell=mu$. A conjugate representative would give a periodic
parsing with count divisible by $\ell$, a contradiction.
\end{proof}

\subsection{Induction on the length of the pattern}
\begin{proof}[Proof of Theorem~\ref{thm:sub}]
Assume $m\ge2$. Work at any bounded depth $s$ with a final finite
prefix code $B$ on $A_s$. Let $N_B(v)$ count the pattern in its labels
on $(\bigcup_{b\in B}R_b)^*$. For each $n$ we prove countability
modulo $m$ for patterns of length at most $n$ for all sufficiently
large $R$, uniformly under any fixed bound on depth and any fixed
polynomial bounds in $1+\log R$ on the codeword lengths $b_i,b$.
These domains themselves have height at most one by
Lemma~\ref{lem:sync}. Every invocation at smaller $n$ below increases
the permitted depth by at most a constant and uses another fixed
polynomial bound, so one choice of sufficiently large $R$ suffices.

The empty pattern has count one. For $n=1$ apply
Lemma~\ref{lem:single} to the labels $B$ with Lemma~\ref{lem:sync}
at length $mb$. Now take $n\ge2$. We use two consequences of induction.
\begin{enumerate}
\item For shorter patterns allow independent position tests modulo
divisors of $d$, with $d$ polynomially bounded in $1+\log R$.
Group $d$ labels at a time, giving the code $B^d$. Enumerate the
occupied groups and the offsets selected in each, retaining the
required residues. Each term is a shorter pattern count on groups
with a fixed integer coefficient. Enumerate the final incomplete
group separately and concatenate its physical label classes. All
splittings are unique.
\item A pattern of length $n$ with one unrestricted position is
countable. Select the other $n-1$ positions. The number of choices
for the missing position is the difference of consecutive indices
minus one, or the initial or final gap. Use the preceding observation
with $d=m$ and the total label count modulo $m$.
\end{enumerate}

Take $\ell$ from Lemma~\ref{lem:group} and set $\Gamma=B^\ell$.
Expand the original pattern by its occupied groups. Terms occupying
fewer than $n$ groups, and terms using the final incomplete group,
use only shorter patterns. For $n$ groups the coefficient is the
product of the internal numbers of choices. We therefore need
length-$n$ patterns on $\Gamma$.

\paragraph{A good label.}
Use $E=\Gamma$ or any packet code on it with packet lengths at most
$m$. A good label $z\in E$ may be used for a new grouping level
by Lemma~\ref{lem:group}. First consider $zv_2\cdots v_n$ with every
$v_i\ne z$. Group each run of $z$ with the next other label and use
the cutoff $R$. For any choice of $v_2,\ldots,v_n$, the number of
possible initial $z$'s equals
\[
 \text{index of the first selected label in }E
 -
 \text{index of its group in the new parsing}.
\]
Indeed the second index counts just the preceding non-$z$ labels.
Sum the first index by the shorter-pattern result with position
residues on $E$. Sum the second on the new level, specifying the
last label of each selected group and summing over its cutoff field.
Append the final run by $R_z^*$, star-free by Lemma~\ref{lem:sync}.
If there is no other label the case under consideration is empty.

If $z$ occurs again, replace one later occurrence by an unrestricted
label minus the sum of all non-$z$ labels, and induct on the number
of later occurrences. Finally write a pattern as $p z q$ with no $z$
in $p$. Expand $N_E(p)N_E(zq)$ by the order and coincidences of the
chosen positions. Coincidences give shorter patterns. Among the
shuffles counted with multiplicity, exactly one puts all of $p$
before the first $z$. Every other one moves the first $z$ earlier.
Induction on its position gives the desired count.

\paragraph{Only bad labels.}
Choose a label $a$ of the target $\Gamma$-pattern and use the packet
code $E$ of \eqref{eq:pack} on $\Gamma$. Treat the trailing $a^r$
separately as before. In the expansion by occupied packets only
terms occupying $n$ packets remain. Choosing a single occurrence
in $a^m$ has weight zero modulo $m$. Terms with a good packet have
just been handled. A remaining term of nonzero weight uses bad packets
\[
                 a^{i_1}v_1,\ldots,a^{i_n}v_n,\qquad v_j\ne a .
\]
At least one $i_j$ is positive since the target contains $a$.
By the binary-code argument of Lemma~\ref{lem:single}, that $v_j$
is good and for each $v_j$ at most one exponent is bad. On the
complete-packet domain,
\[
 N_\Gamma(v_1\cdots v_n)=
 \sum_{0\le r_1,\ldots,r_n<m}
 N_E\big((a^{r_1}v_1)\cdots(a^{r_n}v_n)\big).
\]
Every non-$a$ label is the unique non-$a$ end of its packet.
The left side contains a good label and all summands other than the
desired one contain a good packet. Subtraction finishes the induction.

Take depth zero and $B=P$. The grouping argument in item 1 now
applies at the full pattern length with $d$ the least common multiple
of the given position moduli. This proves the theorem.
\end{proof}

\end{document}